\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,amsthm,microtype}
\usepackage[paper=a4paper,left=27.5mm,right=27.5mm,top=27mm,bottom=29mm,headheight=15pt,headsep=13pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr,enumitem}
\definecolor{ink}{RGB}{21,52,79}
\definecolor{ocean}{RGB}{6,99,107}
\usepackage{titlesec,aliascnt}
\usepackage[bookmarksnumbered=true,colorlinks=true,allcolors=ocean,
pdftitle={Tensor recognition for finite simple groups of types ²B₂, G₂, ²G₂, ³D₄ and ²F₄},
pdfsubject={Complex fusion categories with the character ring of a finite simple group},
pdfauthor={S\'ebastien Palcoux},
pdfkeywords={fusion categories, character rings, Drinfeld centers, cyclic Sylow subgroups, groups of Lie type}]{hyperref}
\usepackage{bookmark}
\usepackage[capitalize,noabbrev]{cleveref}
\usepackage{needspace}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{ocean}{\thesection}}{0.65em}{}
\titleformat{\subsection}{\large\bfseries\color{ink}}{\thesubsection}{0.65em}{}
\titleformat{\subsubsection}{\normalsize\bfseries\color{ink}}{\thesubsubsection}{0.65em}{}
\newtheoremstyle{mainth}{9pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}{\itshape}{}{\bfseries\color{ink}}{.}{.55em}{}
\theoremstyle{mainth}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}
\newtheorem*{mainthm}{Main theorem}
\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\Ind}{Ind}

\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PSL}{PSL}

\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\OO}{\mathcal O}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\stage}[1]{\par\medskip\noindent{\bfseries\color{ocean}#1.}\enspace}
\setlist[enumerate]{itemsep=3pt,topsep=4pt,parsep=1pt}
\hypersetup{bookmarksdepth=2}
\DeclareMathOperator{\SU}{SU}
\DeclareMathOperator{\PSU}{PSU}

\DeclareMathOperator{\Tr}{Tr}
\newcommand{\FF}{\mathbb F}
\newcommand{\QQ}{\mathbb Q}

\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\Aref}[1]{\cite[#1]{A}}
\titleformat{\part}[display]{\bfseries\Large\color{ink}}{\normalsize\color{ocean} PART \thepart}{0.35em}{}
\titlespacing*{\part}{0pt}{0pt}{4pt}
\title{\color{ink}Tensor recognition for finite simple groups\\of types \({}^2B_2\), \(G_2\), \({}^2G_2\), \({}^3D_4\) and \({}^2F_4\)}
\author{S\'ebastien Palcoux}
\date{\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript.\\
Complete human verification is pending.}
\begin{document}
\pdfbookmark[0]{Title and abstract}{title-page}
\maketitle
\begin{abstract}
For each finite simple exceptional group of Lie type of relative
rank at most two, the based character ring determines the complex
representation category up to tensor equivalence. This includes
the Suzuki, Ree, triality and Tits groups. We use inversion on
a cyclic torus in rank one. In rank two we study signed degree
equations in the Drinfeld center by interpolation, a cubic
moment and comparison of values on different tori.
\end{abstract}
\pdfbookmark[0]{Contents}{contents}
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0pt}{2.2em}}
\renewcommand*\l@part[2]{\addpenalty{-300}\addvspace{4pt}\noindent{\color{ink}\bfseries #1}\hfill #2\par\nobreak}
\fontsize{9.1}{10.1}\selectfont\tableofcontents
\makeatother
\endgroup
\clearpage
\section{Introduction}\label{sec:introduction}
Let \(R(G)\) be the complex representation ring of a finite
group \(G\), with its basis of irreducible characters. We say
that \(G\) has \emph{tensor recognition} if
\[
 K_0(\mathcal C)\simeq R(G)\text{ as based rings}
 \quad\Longrightarrow\quad
 \mathcal C\simeq_\otimes\Rep_{\CC}G
\]
for every complex fusion category \(\mathcal C\).
The equivalence need not realize the chosen labeling. We
study \cite[Conjecture 1.2]{PalcouxHexagon} for the exceptional
groups of Lie type of relative rank at most two.

\begin{mainthm}
The following groups have tensor recognition.
\begin{enumerate}
\item \({}^2B_2(2^{2m+1})\) and \({}^2G_2(3^{2m+1})\), for \(m\ge1\).
\item \({}^3D_4(q)\) for every prime power \(q\), and \(G_2(q)\)
for every prime power \(q\ge3\).
\item \({}^2F_4(2^{2m+1})\) for \(m\ge1\).
\item The three simple derived groups \({}^2G_2(3)'\),
\(G_2(2)'\) and \({}^2F_4(2)'\).
\end{enumerate}
\end{mainthm}
The finite field enters through the definition of the group.
Throughout the paper all fusion categories and all ordinary
representations are over \(\CC\). The letter \(p\) in \(q=p^f\)
refers to the finite field. In particular we assume no
integral model of an associator.

The first two derived groups are \(\PSL_2(8)\) and
\(\PSU_3(3)\), respectively \cite{MTgroups}. They follow
from \Aref{Corollary 10.2} and the main theorem of \cite{U}
by transport of the based ring. The Tits group requires
a different argument. The group \({}^2B_2(2)\) is solvable.

\subsection{The role of the normalizer}
We use cyclic Sylow subgroups whose nonidentity elements
have a common cyclic centralizer. The order \(r\) of the
automorphism group induced by the normalizer controls how
many terms can occur in a signed degree equation. In rank one
we have \(r=2\) and inversion alone suffices. In the other
cases we use one or more of the following tori. The last
column gives \(r=[N_G(P):C_G(P)]\) for the Sylow subgroups
\(P\) used in the simple group \(G\).
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Group & Torus order & \(r\)\\
\midrule
\({}^2B_2(q),{}^2G_2(q)\) & \(q-1\) & \(2\)\\
\({}^3D_4(q)\) & \(q^4-q^2+1\) & \(4\)\\
\(G_2(q)\) & \(q^2-\delta q+1\) & \(6\)\\
\({}^2F_4(q),\ q=2t^2\ge8\) & \(q^2+q+1\pm2t(q+1)\) & \(12\)\\
 & \(q^2-q+1\) & \(6\)\\
\({}^2F_4(2)'\) & \(13\) & \(6\)\\
\bottomrule
\end{tabular}
\end{center}
Here \(\delta=1\) for \(q\equiv1\bmod3\), and \(-1\)
otherwise. We specify the primes used in each torus below.

For triality, three conjugates of a long-root element cannot
reach the torus. Four moments counting the constant moment
therefore vanish in the ordinary character ring. An arithmetic
bound gives the same vanishing in the center, and both sets
of moments lead to the same interpolation problem on five points.
In \(G_2\) the third moment is positive. We use this to force
a quadratic relation between two functions on at most seven
points. We use the valuations of differences between these
points to isolate a short sum of signed degrees. For the large Ree
groups we compare the two tori of index twelve and use
unitarity on four further tori of square order. For the Tits
group we start instead with the restriction of Steinberg.

The proofs use general degree formulas and explicit integer
arithmetic, including separate arguments for small fields.
They require no precomputed ordinary character tables.
Parts I and II develop the cases of rank one and triality.
Part III treats \(G_2\). Part IV treats \({}^2F_4\) including
the Tits group. Each part uses the notation of the following
section and specifies its own numerical parameters.

\section{Local results used in the proof}\label{sec:local}
Fix a based isomorphism as in the definition. We recall the
results on the Drinfeld center \(\mathcal Z=Z(\mathcal C)\)
that will be used. The categorical reduction and the rotation
identity originate in \cite[Propositions 2.1 and 7.1]{PalcouxHexagon}.
We use the proofs in \Aref{\S\S2--6} and the extensions in
\cite[Parts I and II]{U}.

\subsection{The reduction}
Use the positive spherical structure. For each simple label
\(i\) of \(\mathcal Z\) write \(e_i\), or simply \(i\),
for the corresponding basis vector and write \(0\) for the
unit. Denote by \(F\) the forgetful functor and also its map
on Grothendieck rings. Then \(\chi_i=F(i)\) is an actual
ordinary character of \(G\), and \(d_i=\chi_i(1)\) divides
\(|G|\). Each conjugacy class has a canonical label \(X_g\)
of degree \(|g^G|\). Precisely these labels contain the
ordinary trivial character after forgetting, each once.
In the convention of \Aref{\S2}, the normalized modular
matrix \(S\) is symmetric unitary, and the characters
\(\lambda_i(H)=|G|(SH)_i/d_i\) of the fusion ring satisfy
\begin{equation}\label{eq:class}
 d_i\lambda_i(j)=d_j\lambda_j(i),\qquad
 S_{X_g,i}=\frac{\chi_i(g)}{|C_G(g)|},\qquad
 \lambda_i(X_g)=|g^G|\frac{\chi_i(g)}{d_i}.
\end{equation}
They take values in the ring \(\OO\) of algebraic integers.

Each group under consideration is distinguished among
nonabelian finite simple groups by its order, by the order
theorem of Artin and Tits \cite[Theorem 5.1]{KLST}.
Indeed none belongs to the unequal groups in the pairs
\(\PSL_4(2),\PSL_3(4)\) or \(B_n(q),C_n(q)\) for odd \(q\)
and \(n\ge3\), as recalled in \cite[\S1]{U}.
For each simple group of fixed points the Steinberg character
has prime-power degree greater than one \cite[Chapter 7]{Carter}.
We verify that hypothesis for the Tits group in
\cref{Ti:lem:two}. Thus by \cite[Proposition 1.1]{U}
it suffices to contradict simplicity of \(\mathcal Z\).
Whenever we assume it simple, \Aref{Lemma 2.1} gives
\begin{equation}\label{eq:strict}
 |\lambda_i(j)|<d_j\quad(i,j\ne0),\qquad
 d_i>1\text{ and }d_i\text{ is not a prime power for }i\ne0 .
\end{equation}
If some nontrivial cyclic Sylow subgroup has a fixed cyclic
centralizer on its nonidentity elements and its normalizer
acts by a group of order two, the conclusion already follows
by \cite[Corollary 1.2]{U}.

\subsection{The columns}
Here is the form of \cite[Theorems 2.1 and 3.1,
Propositions 4.1, 4.2 and 4.3, Corollary 4.5]{U} used for \(r\ge4\).
Take a nonempty set of primes \(\pi\). At each \(\ell\in\pi\)
let \(P_\ell\) be cyclic Sylow of order \(R_\ell>1\).
Assume
\[
 C_G(x)=T\quad(1\ne x\in P_\ell),\qquad
 [N_G(P_\ell):T]=r
\]
with the same cyclic \(T\) and even \(r\) at each prime.
Write \(d=[G:T]\), \(R=\prod_{\ell\in\pi}R_\ell\).
In \(\Irr P_\ell\) the normalizer acts freely off the trivial
character. Extend representatives of the nontrivial orbits
to \(T\) by making them trivial on the direct complement.
Call the extensions \(\xi_\alpha\), the index \(\alpha\)
specifying also the prime, and call them charges. We use
\(N=\sum_\ell (R_\ell-1)/r\ge2\) here.
The extra hypothesis at a transitive prime in
\cite[Theorem 3.1]{U} holds since \(T\) is cyclic.

There are integral vectors \(V_\alpha\) of degree zero
with \(F(V_\alpha)=\Ind_T^G(1-\xi_\alpha)\). Their pairwise
inner products are \(r+1_{\alpha=\beta}\). They have the form
\begin{equation}\label{eq:shape}
 V_\alpha=C+\sigma\left(e_{j_\alpha}+b\sum_\beta e_{j_\beta}\right),
 \quad C=\sum_{i\in I}c_i e_i,\qquad
 \sum_{i\in I}c_i^2=r-Nb^2-2b\le r ,
\end{equation}
where \(\sigma=\pm1,\ b\in\ZZ\). The constant rows \(I\)
have \(c_i\ne0\), including \(c_0=1\). The varying labels
\(j_\alpha\) are distinct, outside \(I\), of the same degree.
The columns are supported at twist one and contain no
canonical position besides the unit. For \(i\in I\)
and every integral test \(H\),
\begin{equation}\label{eq:ci}
 d_i\equiv c_i\bmod R,\qquad d_i\mid c_i d,\qquad
         \lambda_i(H)\equiv\deg H\bmod R\OO .
\end{equation}
For the divisor use the proof of \cite[Proposition 4.2]{U}
at a prime with at least two orbits, where cyclicity gives
\(A_\beta=1\) in that proof. Such a prime exists since
one orbit forces \(\ell=r+1\) and \(R_\ell=\ell\).
If \(i\) occurs in one of the columns at \(\ell\), then
for every column at that prime
\begin{equation}\label{eq:pair}
       \langle\chi_i,F(V_\alpha)\rangle_G=V_\alpha(i).
\end{equation}
For \(V=V_\alpha\) and any integral test \(H\),
\begin{equation}\label{eq:div}
 \mathfrak m_V(H)=\sum_i V(i)d_i\lambda_i(H)
      =\sum_j H(j)d_j\lambda_j(V)\in d\OO .
\end{equation}
If the charge has prime order \(\nu\), every nonzero
\(\lambda_j(V)\) is \(r\) minus the sum of an orbit of
\(r\) primitive \(\nu\)-th roots. In particular \(d\mid d_j\)
there. Inversion makes every such value positive and its
Galois mean is \(a_\nu=r\nu/(\nu-1)\).

For \({}^3D_4(q),G_2(q)\) and \({}^2F_4(q)\) with simple
group of fixed points, consider the applications in which
\(|T|=R\). The rational ranks of group and torus
are both even. All nonidentity elements of \(T\) are regular
semisimple with centralizer \(T\). Thus
\begin{equation}\label{eq:DL}
 F(V_\alpha)=R_T^G(1)-\rho_\alpha,\qquad
                 \rho_\alpha=R_T^G(\xi_\alpha).
\end{equation}
Indeed Deligne--Lusztig induction on the right gives a
difference vanishing at unipotents by the Green function
formula and on classes whose semisimple part misses \(T\).
A nonidentity semisimple part in \(T\) has no nontrivial
commuting unipotent, and the regular semisimple value
formula gives the same difference of normalizer sums as
ordinary induction. By orthogonality the \(\rho_\alpha\)
are distinct irreducibles of degree \(B=d/|G|_p\), orthogonal
to \(R_T^G(1)\), whose squared norm is \(r\)
\cite[Chapter 7]{Carter}. Here the action on the dual torus
is free away from the trivial character by cyclicity.
By \cite[Corollary 4.5]{U}, if \(p\mid d_i\) at all nonunit
constant positions, the labels can be indexed so that
\begin{equation}\label{eq:lift}
 V_\alpha=C-e_{Y_\alpha},\qquad
 \chi_{Y_\alpha}=\rho_\alpha,\qquad F(C)=R_T^G(1),\qquad
 \sum_{i\in I}c_i^2=r,\qquad \sum_{i\in I}c_i d_i=B.
\end{equation}

\subsection{A bound for products of arbitrary simple objects}
In \eqref{eq:shape} take a charge of prime order \(\nu\)
and set \(V=V_\alpha\). Suppose either \(b=0\) or all
the charges in the list have prime order. In the first
case keep the varying position of \(V\) as a single extra
point \(*\). In the second case if \(b\ne0\), combine
all the varying positions into \(*\). For a simple \(H\)
of degree \(d_H<d\) this is possible since \(\lambda_H(V_\beta)=0\)
for all \(\beta\) in that case. Subtraction and symmetry
give the same eigenvalue \(\lambda_*(H)\) at each varying
position. For products of such letters use multiplicativity.
Define
\begin{equation}\label{eq:weights}
 W_i=c_i d_i\ (i\in I),\qquad W_*=-\sum_{i\in I}W_i,\qquad
 M(f)=\sum_{i\in I\cup\{*\}} W_i f_i .
\end{equation}
In particular \(M(\lambda(H))=\mathfrak m_V(H)\).
There is no nonempty proper zero subsum of weights. Indeed
take complements to omit the star, and reduce modulo any
\(\ell\mid R\), using \(W_i\equiv c_i^2\) with the sum
of squares at most \(r<\ell\). Thus \(W_*\) is prime to
\(R\). Since \(\mathfrak m_V(H)=0\) for a simple of
degree less than \(d\), \eqref{eq:ci} implies
\(\lambda_*(H)\equiv d_H\bmod R\OO\) as well.

\begin{lemma}\label{lem:moment}
Let \(H_1,\ldots,H_j\) be simple objects of degree below \(d\).
Suppose the moment of every proper subproduct vanishes.
Then
\begin{equation}\label{eq:van}
  a_\nu\prod_{s=1}^j(d_{H_s}/R)<d
             \quad\Longrightarrow\quad
               \mathfrak m_V(H_1\cdots H_j)=0 .
\end{equation}
Without the inequality the moment lies in \(d R^j\OO\)
and its Galois mean lies between zero and
\(a_\nu\prod_s d_{H_s}\).
If the center is simple and \(H\ne0\) is a simple of degree
below \(d\), the first nonzero moment on powers of \(H\)
has some order \(j\) satisfying
\begin{equation}\label{eq:gap}
          2\le j\le |I|,\qquad a_\nu(d_H/R)^j\ge d.
\end{equation}
\end{lemma}
\begin{proof}
The empty product has zero moment since \(V\) has degree
zero. With all proper subproducts having zero moment,
subtract \(d_{H_s}\) from each factor in \eqref{eq:weights}.
This gives a divisor \(R^j\), in addition to the coprime
divisor \(d\) in \eqref{eq:div}. By the second expression
in \eqref{eq:div}, every conjugate is nonnegative, and
the mean bound follows from the spectrum of \(V\).
The arithmetic-geometric mean inequality and the algebraic
norm now prove \eqref{eq:van}. For powers of \(H\),
Vandermonde inversion rules out vanishing through order
\(|I|\). Otherwise the total weight over each distinct
value would be zero, whereas the unit is the only position
with value \(d_H\) by \eqref{eq:strict}. This proves
\eqref{eq:gap}. When a moment vanishes on an actual
object, all its simple constituents have zero eigenvalue
on \(V\), by positivity.
\end{proof}

\subsection{Two facts about rational tori}
We use rational maximal tori and Lang's theorem as in
\cite{Carter,MTgroups}. Write \(W_0\) for the absolute Weyl
group and \(Y\) for the cocharacter lattice. On a rational
torus the Steinberg endomorphism acts on \(Y\) by a matrix
\(L\) normalizing \(W_0\). The torus order is
\(|\det(1-L)|\), and the rational Weyl group is
\(C_{W_0}(L)\). The \(\ell\)-torsion of the rational torus,
for \(\ell\ne p\), identifies after a choice of primitive
root with the kernel of \(1-L\) on \(Y/\ell Y\).

\begin{lemma}\label{lem:regular}
Suppose an operator \(A\) normalizes \(W_0\), has
irreducible characteristic polynomial over \(\QQ\),
and is invertible over \(\ZZ_{(\ell)}\) on the localized
lattice. If \(\ell\nmid |W_0|\), every nonzero eigenvector
of its reduction on \(Y/\ell Y\) has trivial stabilizer
in \(W_0\). A point of the torus represented by such a
vector therefore has the algebraic torus as its full
centralizer.
\end{lemma}
\begin{proof}
The stabilizer \(K\) is normalized by \(A\). The averaging
projector of \(K\) is integral at \(\ell\), and its reduction
fixes the vector. Its rational image is consequently nonzero
and \(A\)-stable. Irreducibility makes the image the whole
space. This proves \(K=1\). No root can take value one
since its reflection would stabilize the vector. The
connected centralizer is therefore the torus, and any other
centralizing element would normalize the torus with trivial
Weyl image.
\end{proof}

For a unipotent irreducible \(\rho\) and a regular \(t\) with
torus centralizer \(T\), Fourier inversion and the semisimple
character formula give
\(\rho(t)=\sum_{\xi\in\Irr T}\langle\rho,R_T^G(\xi)\rangle_G\,\xi(t)
=\langle\rho,R_T^G(1)\rangle_G\)
by orthogonality of geometric series. For a constant row \(i\),
\eqref{eq:ci} gives the congruences of \cite[Theorem 7.2]{U}.
Thus if an orbit of \(a\) weights detects every nonidentity
semisimple parameter, \(R>2a(d_i)_p\) forces all constituents
of \(\chi_i\) to be unipotent.

\clearpage
\part{Relative rank one}
\section{The Suzuki and small Ree groups}\label{sec:rankone}
\begin{theorem}\label{thm:rankone}
For \(p=2,3\), respectively, and \(q=p^{2m+1}\) with \(m\ge1\),
the groups \({}^2B_2(q)\), \({}^2G_2(q)\), respectively,
have tensor recognition.
\end{theorem}
\begin{lemma}\label{lem:split}
Let \(p=2\) or \(3\), \(q=p^{2m+1}\), \(m\ge1\).
Take \(G={}^2B_2(q)\) for \(p=2\) and \(G={}^2G_2(q)\)
for \(p=3\). The torus in a rational Borel is cyclic of
order \(q-1\). Every nonidentity element of odd order
in it has centralizer equal to this torus. The normalizer
acts by inversion.
\end{lemma}
\begin{proof}
Use the simply connected algebraic group \(\mathbf G\)
with the Suzuki or Ree endomorphism \(F\), and a stable
Borel pair with maximal torus \(\mathbf T\). We recall
the root datum description \cite{Carter,MTgroups}. For the
short and long simple roots \(\alpha,\beta\), the pullback
interchanges the roots with factors
\[
 F^*\alpha=p^m\beta,\qquad F^*\beta=p^{m+1}\alpha .
\]
Put \(b=p^{m+1}\). The simple root values identify
\(\mathbf T\) on algebraically closed points with a pair
of multiplicative coordinates. For \(G_2\) the root
lattice is the weight lattice, and for \(B_2\) the
index is two in characteristic two, so the kernel on
points is trivial and the isogeny is onto. Thus
\[
 T=\mathbf T^F=\{t:\alpha(t)=x,\ \beta(t)=x^b,\ x^{q-1}=1\}.
\]
In particular \(T\) is cyclic of the asserted order.

Let \(t\in T\) have odd order \(a>1\).
If a root \(i\alpha+j\beta\) is trivial at \(t\), then
\(a\mid i+bj\). Since \(b^2=pq\) and \(q\equiv1\bmod a\),
it follows that \(a\mid i^2-pj^2\).
In type \(B_2\) the positive roots have coefficient pairs
\((1,0),(0,1),(1,1),(2,1)\), giving respectively
\(1,-2,-1,2\). In type \(G_2\) append \((3,1),(3,2)\);
the six values are \(1,-3,-2,1,6,-3\).
None is divisible by an odd \(a>1\) coprime to \(p\).
Thus \(t\) is regular semisimple. Its centralizer in
\(\mathbf G\) is \(\mathbf T\), using connectedness
of semisimple centralizers in a simply connected semisimple
group \cite{MTgroups}. Taking fixed points gives \(C_G(t)=T\).

Write the Weyl group as the dihedral group generated by
the two simple reflections \(s,u\), with \(c=su\) of order
\(h=4\) or \(6\). The endomorphism interchanges \(s,u\)
and takes \(c\) to \(c^{-1}\). A fixed reflection
\(sc^i\) would require \(2i\equiv1\bmod h\), impossible.
The fixed rotations are \(1,c^{h/2}\). The latter acts
by inversion. Both lift to rational normalizer elements
by Lang's theorem on \(\mathbf T\). Conversely a normalizer
of the finite torus also normalizes the algebraic torus,
using the algebraic centralizer of any nontrivial odd-order
element of \(T\). Such an element exists since \(q-1\)
is odd and greater than one in the Suzuki case, and
\(q\equiv3\bmod 8,\ q>3\) in the Ree case. This computes
the entire action.
\end{proof}

\begin{proof}[Proof of \cref{thm:rankone}]
The group in each case is simple, of order
\(q^p(q^p+1)(q-1)\) \cite{Carter,MTgroups}. As in
\cref{lem:split} choose an odd prime \(\ell\) dividing
\(q-1\). Since \(q^p+1\equiv2\bmod\ell\), the Sylow
\(\ell\)-subgroup \(P\) of \(T\) is Sylow in \(G\).
All its nonidentity elements have centralizer \(T\),
so \(N_G(P)\) normalizes \(T\). The converse holds since
\(P\) is characteristic in \(T\). Thus the normalizer
acts by inversion with index two. Apply
\cite[Corollary 1.2]{U}.
\end{proof}

\clearpage
\part{Triality}
\section{A cyclic torus and a highest root group}
\begin{theorem}\label{Tr:goal}
The groups \({}^3D_4(q)\) have tensor recognition for
every prime power \(q\).
\end{theorem}
The notation will be
\[
        a=q^6,\qquad Q=a^2,\qquad B=(a-1)^2,\qquad
         R=q^4-q^2+1,\qquad d=QB .
\]
The group order \cite{Carter,MTgroups} is
\[
       q^{12}(q^2-1)(q^6-1)(q^8+q^4+1)=Rd .
\]
The simply connected group of type \(D_4\) with triality
Frobenius has these fixed points, with no central division,
since triality permutes the three nonidentity elements
of the center in odd characteristic. The group is simple
also at two. Each prime \(\ell\) of \(R\) has order twelve
on \(q\). Indeed \(R\) is prime to six and
\((q^2+1)R=q^6+1\), with \((q^2+1,R)=1\).
Thus \(\ell\equiv1\bmod12\), \(d\) is prime to \(R\)
and \(d\equiv4\bmod R\).

\begin{lemma}\label{Tr:lem:T}
There is a cyclic maximal torus \(T\) of order \(R\).
Each \(1\ne t\in T\) has centralizer \(T\).
The normalizer acts with order four and freely off the
identity. On the orthogonal eight-space over the algebraic
closure no such \(t\) has eigenvalue one.
\end{lemma}
\begin{proof}
Take a prime divisor \(\ell\) of \(R\) and a rational
maximal torus containing an element of order \(\ell\).
On the cocharacter lattice the Frobenius acts by \(qc\),
with \(c\) in the coset of triality in the diagram
extension of the Weyl group \(W\)
\cite[Chapter 3]{Carter}. The order formula
\(|\det(qc-1)|\) implies that some cyclotomic factor
of \(\det(X-c)\) vanishes on \(q^{-1}\) modulo \(\ell\).
Its index has the form \(12\ell^j\), and degree four
forces the whole polynomial to be \(\Phi_{12}\).
Thus the order is \(R\). At each prime of \(R\) the
polynomial has distinct roots on reduction. The kernel
of \(qc-1\) modulo that prime has dimension one, proving
cyclicity by the torus torsion description.

An element of any such prime order gives a vector \(y\)
in this kernel, on choosing a primitive root of unity.
Since \(|W|=2^3\cdot4!\), \cref{lem:regular} with
\(A=c\) shows that its centralizer is the torus.
For the eight-space use the usual signed coordinates
of \(D_4\) at the odd prime. The signed permutation
\(c^3\) belongs to \(W\), with square \(-1\).
Thus it is two negative cycles of length two. A zero
coordinate of its eigenvector \(y\) would give two zero
coordinates and a vanishing root. This excludes eigenvalue
one on the eight-space, whose weights are the signed
coordinate vectors. Both assertions extend to every
nonidentity element by passing to a prime-order power.

The rational Weyl group is \(C_W(c)\), by Lang's theorem.
The full rational endomorphism algebra commuting with \(c\)
is the field \(\QQ(\zeta_{12})\). Its finite order units
are powers of \(c\), since its roots of unity have order
dividing twelve. The powers in \(W\) are precisely those
of \(c^3\). This proves the normalizer assertion, including
freeness by the centralizer result.
\end{proof}

\begin{lemma}\label{Tr:lem:z}
A nonidentity element \(z\) of the highest root group
has class size \(D=R(a-1)\), and is conjugate to all
its nonidentity powers. Every ordinary character \(\chi\)
of positive degree satisfies
\begin{equation}\label{Tr:eq:ratio}
             q^5\mid\chi(1)-\chi(z),\qquad
             \chi(z)/\chi(1)\ge-1/(q^2-1).
\end{equation}
No product of fewer than four conjugates of \(z\)
belongs to \(T\setminus\{1\}\).
\end{lemma}
\begin{proof}
We recall the root description to include even fields.
Let \(\alpha_2\) be the central node and
\(\alpha_1,\alpha_3,\alpha_4\) the outer nodes.
The highest root is
\(\theta=\alpha_1+2\alpha_2+\alpha_3+\alpha_4\).
The parabolic omitting the central node has radical \(U\)
of order \(q^9\). Its center is the root group of
\(\theta\). The eight remaining roots are \(\alpha_2\)
plus sums over subsets of the three outer nodes.
The only commutators pair complementary subsets, with
structure constants \(\pm1\) by the simply laced
root system \cite{Carter,MTgroups}.
This gives a nondegenerate alternating form over \(\FF_q\)
on \(U/Z(U)\). Indeed the pairing descends under the
triality Frobenius and is nondegenerate after extension
of scalars.

The centralizer lies in the indicated parabolic by
Bruhat decomposition. Both Borel factors preserve
the highest root group, so the Weyl element must fix
\(\theta\). Its stabilizer is generated by the outer
simple reflections. On the Levi the action on the
center is the character \(\theta\), with kernel
the three outer \(\SL_2\)'s over the algebraic closure.
Indeed its pairing with the central simple coroot is
one and its pairings with the others are zero.
That coroot is rational, so all nonzero parameters
are conjugate. The rational kernel is
\(\SL_2(q^3)\) by cyclic permutation. Hence
\[
                  |C_G(z)|=q^9 q^3(q^6-1),
\]
which proves the class size.

At any nontrivial central character of \(U\), a simple
module has trace zero off the center by conjugation and
therefore dimension \(q^4\) by orthogonality. All nonzero
central characters occur with equal multiplicity in a
restriction from \(G\). This gives the divisor in
\eqref{Tr:eq:ratio}. For the lower bound take the commuting
root groups of \(\theta,\alpha_2\). Together with the
root \(\theta-\alpha_2\) these roots belong to a closed
subsystem of type \(A_2\) fixed by triality. The two
commuting groups form the line or plane radical in
the split subsystem, whose \(q^2-1\) nonidentity elements
are conjugate to \(z\). Average over this radical.
Finally \(z-1\) has rank two on the orthogonal eight-space,
by the usual root matrices. The rank of the difference
from the identity is subadditive on products. Apply
\cref{Tr:lem:T}.
\end{proof}

\section{Two products on five positions}

\begin{lemma}\label{Tr:lem:nodes}
Suppose five or fewer positions consist of a set \(I\)
including \(0\), and one further position \(*\).
They have nonzero integral weights \(W_i\) summing to
zero with no proper nonempty zero subsum. Assume
\[
 W_0=1,\quad W_*=-B,\quad
   W_i\equiv1\bmod R\ \text{if }|I|=4,\ i\in I .
\]
Let \(v_i\in\ZZ\) have \(v_0=a,\ v_*=0\), and suppose
\[
   \sum W_i v_i^j=0\quad(1\le j\le3),\qquad
     \sum W_i v_i^4=dn,\quad n\in\ZZ,\quad |n|\le 8 ,
\]
with \(v_i<a\) off the unit. Then
\[
         \{v_i:i\in I\}=\{a,1,q^3,-q^3\},\qquad
            W_{\{v=1\}}=Q .
\]
\end{lemma}
\begin{proof}
The first four moments including the constant force
at least five distinct values, by Vandermonde inversion.
Evaluation on \(\prod_{j\ne i}(T-v_j)\) gives
\begin{equation}\label{Tr:eq:der}
             W_i\prod_{j\ne i}(v_i-v_j)=dn>0 ,
\end{equation}
where the sign follows at zero index. Modulo \(R\)
the first three power sums on \(I\) vanish. The known
root \(a\) and Newton's identities give
\(\prod_{i\in I}(T-v_i)\equiv T^4-a^4\).
Using its derivative at \(a\) and multiplying by \(a\)
gives \(dn\equiv4a^4\equiv4\bmod R\).
Since \(d\equiv4\), \(R\ge13\), we obtain \(n=1\).

Write \(u,v,w\) for the three unknown numbers. The
equations at the star and unit give
\[
           uvw=-a,\qquad (a-u)(a-v)(a-w)=a(a-1)^2 .
\]
Thus each is a signed power of \(p\), allowing exponent
zero. Expansion and division by \(a^2\) give
\[
               u+u^{-1}+v+v^{-1}+w+w^{-1}=2 .
\]
A greatest exponent is positive and cannot occur just
once, by valuation at \(p\). Two numbers of equal absolute
value are opposites by distinctness. Their contributions
cancel, leaving the third equal to one. The product
gives the other two as \(\pm q^3\), and \eqref{Tr:eq:der}
at one has derivative product \((a-1)^2=B\).
\end{proof}

\section{The ordinary calculation}

Take a nontrivial character \(\xi\) of \(T\) of prime
order \(\nu\mid R\), and put
\[
       \Delta=\Ind_T^G(1-\xi)=R_T^G(1)-\rho_\xi .
\]
Here \(\rho_\xi=R_T^G(\xi)\) is irreducible of degree
\(B\), and the trivial Deligne--Lusztig induction is
orthogonal to it, has degree \(B\), norm squared four,
and contains the unit once. Indeed the torus has split
rank zero, \(G\) has relative rank two, and the rational
Weyl group acts freely on nontrivial parameters. Apply
torus orthogonality and the degree and semisimple value
formulas \cite[Chapter 7]{Carter}. They also give the
displayed equality since both sides vanish outside
classes meeting \(T\setminus\{1\}\), and there both
are four minus the sum of the four normalizer images
of \(\xi\). These values are real in \([0,8]\), since
the action contains inversion.

For an ordinary irreducible \(\rho\), set
\[
             v_\rho=1+(a-1)\rho(z)/\rho(1).
\]
For \(\rho_\xi\) the second term is \(\rho_\xi(z)/(a-1)\).
It is integral by class scalar integrality and
\((R,a-1)=1\). It is congruent to \(a-1\) modulo
\(q^5\) by \cref{Tr:lem:z}, with absolute value at most
\(q^6/\sqrt{a-1}\) by column orthogonality.
Thus \(v_{\rho_\xi}=0\) for all \(q\ge2\).

\begin{lemma}\label{Tr:lem:ordinary}
The four terms of \(R_T^G(1)\) have coefficients
\(\pm1\) and values \(a,1,q^3,-q^3\) of \(v_\rho\).
At \(q=2\) the only negative term has degree \(324\)
and normalized trace \(1/9\) at \(z\).
\end{lemma}
\begin{proof}
The coefficient of the unit already uses one of the
four squares. Thus three more distinct terms occur with
signs. On any \(t\in T\) of prime order \(\ell\mid R\)
the value of such a unipotent character is its coefficient,
by Fourier inversion of the regular semisimple value
formula on \(T\) and orthogonality to the nontrivial
parameters. In fact this holds at all \(1\ne t\in T\).
Restriction to \(T\) therefore gives
\(\rho(1)\equiv c_\rho\bmod R\) for coefficient
\(c_\rho\), since after subtracting \(c_\rho\) copies
of the trivial character the restriction is supported
at one. Thus the degree is prime to \(R\), so \(v_\rho\)
is integral by the ordinary class scalar for \(z\).
Its maximum \(a\) occurs only at the unit by simplicity.

Use the weights \(c_\rho\rho(1)\) and the star
\(-B\) for \(\rho_\xi\). The first four reduce individually
to one modulo \(R\), so no proper zero subsum occurs.
Let \(K\) be the sum of the class of \(z\) in the group
algebra. For \(j\ge0\),
\[
    \sum W_\rho (v_\rho-1)^j=\Delta(K^j)/R^j .
\]
The right side is zero through degree three by \cref{Tr:lem:z}.
At degree four it is bounded in absolute value by
\(8(a-1)^4<8d\). It is divisible by \(d\) since the
integer on the left, multiplied by \(R^4\), is a sum
over classes of size \(d\) of algebraic integers times
\(d\). Now apply \cref{Tr:lem:nodes}. The sign and degree
at \(q=2\) follow by \eqref{Tr:eq:der} at \(v_\rho=8\).
\end{proof}

\section{The signed column in the center}

Assume the center simple, as in \cref{sec:local}.
The Sylow subgroups at the primes of \(R\) are the
corresponding subgroups of \(T\), so the results of \cref{sec:local} apply
with \(r=4\). Indeed \((R_\ell-1)/4\ge3\) at each prime.
Use the constant rows of \eqref{eq:shape}. Since
\(c_0=1\) and \(\sum c_i^2\le4\), all \(c_i\) are signs.
In particular \eqref{eq:ci} gives
\[
   d_i\mid d,\qquad d_i\equiv c_i\bmod R,\qquad
            \lambda_i(X_z)\equiv D\bmod R\OO .
\]

\begin{lemma}\label{Tr:lem:p}
Every nonunit constant degree is divisible by \(p\).
\end{lemma}
\begin{proof}
Suppose first \(q\ge3\) and \(p\nmid d_i\). Use
\cite[Theorem 7.2]{U}, which forces a dual Weyl orbit
of size \(b\) to be trivial on the semisimple parameters
of all ordinary constituents when \(R>2b(d_i)_p\).
Take the orbit of all twenty-four roots of \(D_4\).
Here \(R\ge73\). The roots generate the root lattice,
the character lattice on the adjoint dual side. Hence
every constituent is unipotent. Each nontrivial one
has degree divisible by \(p\) by \cite[Lemma 7.3]{U},
valid for simply laced diagrams including graph twists.
The trivial character is absent, a contradiction.

Now let \(q=2\) and \(d_i\) be odd. Put
\(x_i=\lambda_i(X_z)/13=63\chi_i(z)/d_i\), an integer
by the congruence. Then \(x_i\equiv63\bmod32\)
by \eqref{Tr:eq:ratio}, and \(-21\le x_i<63\)
by the same lemma and faithfulness. Thus \(x_i=-1,31\).
Both are prime to \(63\), so \(63\mid d_i\).
Also \(d_i\mid B=63^2\). Since \(d_i\equiv\pm1\bmod13\),
\(d_i/63\) is a divisor of \(63\) congruent to
\(\pm6\bmod13\), hence seven. Thus \(d_i=441,\ c_i=-1\).
The inner product of \(\chi_i\) with \(\Delta\) equals
\(c_i\) by \eqref{eq:pair}. Since \(441<B\),
\cref{Tr:lem:ordinary} forces the constituent of degree
\(324\) and trace \(36\). The remaining degree \(117\)
can contribute at least \(-39\) and at most \(117\).
Neither \(-7\) nor \(217\) is possible as the total
trace, as required.
\end{proof}

\begin{proof}[Proof of \cref{Tr:goal}]
Apply \eqref{eq:lift} with \cref{Tr:lem:p} and the
ordinary differences above, valid at every nonzero
charge. The column for \(\xi\) is
\(\sum_{i\in I}c_i e_i-e_Y\), where
\(\chi_Y=\rho_\xi\) and \(|I|=4\).
Use \(W_i=c_i d_i,\ W_*=-B\) and
\[
           v_i=1+\lambda_i(X_z)/R\quad(i\in I),\qquad
                              v_*=v_{\rho_\xi}=0 .
\]
Again there is no nonempty proper zero subsum, and
the unit is the unique maximum. For \(1\le j\le4\),
the moment of \((v_i-1)^j\) is an integer divisible
by \(d\) and bounded in absolute value by \(8(a-1)^j\).
Indeed multiply by \(R^j\) and apply the whole-index
divisibility in \cite[Proposition 4.1]{U} to \(X_z^j\).
For the bound use symmetry of the modular matrix and
\cite[Proposition 4.3]{U}, which bounds every eigenvalue
of the column by eight. Now \(8(a-1)^3<d\), so the
moments vanish through order three. The same conclusions
hold after restoring the shift by one. By
\cref{Tr:lem:nodes} a nonunit constant degree is \(Q\),
contradicting simplicity.
\end{proof}

\clearpage
\part{Type \texorpdfstring{\(G_2\)}{G2}}
\section{The cubic obstruction}
\begin{theorem}\label{G:goal}
The groups \(G_2(q)\) have tensor recognition for every
prime power \(q\ge3\).
\end{theorem}
Set \(G=G_2(q)\). Work throughout this part under the
assumption that the center is simple.

The maximal torus we use has normalizer index six.
On the resulting signed column there are at most
seven positions. A long-root element gives a canonical
simple \(X\) for which the third moment is strictly
positive. A sufficiently small simple gives a second
function on the positions. We show that the first
function is quadratic in the second, and use the bound
of two on its fibers in the degree equation. To choose
the terms in that equation we compare the valuations
of the differences of interpolation points.

\section{A torus reached by three long-root elements}
\label{G:sec:torus}

Set
\[
 \begin{gathered}
 \delta=\begin{cases}1&q\equiv1\bmod3,\\-1&q\not\equiv1\bmod3,\end{cases}
 \qquad R=q^2-\delta q+1,\qquad Q=q^6,\\
 B=(q^2-1)^2(q^2+\delta q+1),\qquad d=QB .
 \end{gathered}
\]
The order formula gives \(|G|=Rd\).
Every prime divisor \(\nu\) of \(R\) has order
six on \(q\) for \(\delta=1\), three for
\(\delta=-1\). Indeed \(R\) is odd and prime to three.
In particular \(\nu\equiv1\bmod6,\ (d,R)=1\)
and \(R\ge13\).

\begin{lemma}\label{G:lem:torus}
There is a cyclic maximal torus \(T\) of order \(R\).
For every \(1\ne t\in T\) one has \(C_G(t)=T\),
and the normalizer acts freely off the identity with
order six. The degree of the canonical label of
a nonidentity long-root element \(z\) is
\[
                           D=q^6-1 .
\]
Every nonidentity element of \(T\) is a product of
three conjugates of \(z\).
\end{lemma}
\begin{proof}
We recall the relevant root system facts
\cite{Carter,MTgroups}. The long roots form a closed
subsystem of type \(A_2\). Its subgroup is \(\SL_3\)
over the algebraic closure, since the long coroots
generate the cocharacter lattice. Indeed for short
\(\alpha\) and long \(\beta\) simple, the coroots of
\(\beta,3\alpha+\beta\) are
\(\beta^\vee,\alpha^\vee+\beta^\vee\).
The split subgroup is \(\SL_3(q)\).

There is also a rational conjugate with fixed group
\(\SU_3(q)\). The element \(-1\) of the full Weyl group
normalizes the subsystem, inducing its nontrivial
diagram action modulo the subsystem Weyl group.
Twist by a representative and use Lang's theorem in the
ambient connected group and the classification of the
two Frobenius actions on the simply connected \(A_2\).
In both forms every transvection is conjugate over the
algebraic closure to a long-root element. There is just
one rational class. In fact for the highest root group
the positive Borel acts by the highest root character.
By the Bruhat decomposition an element centralizing
\(z\) must use a Weyl element fixing that root, hence
the identity or the short simple reflection. Its
algebraic centralizer is connected, generated by the
positive radical, the kernel of the highest root on the
torus and the negative short simple root group.
Here the root is primitive and the short simple
\(\SL_2\) centralizes the highest root group.
Lang's theorem gives the rational class assertion.
The corresponding parabolic acts transitively on the
\(q-1\) nonidentity parameters. Its index is
\(1+q+\cdots+q^5\) by the dihedral Weyl group. This
proves the class size.

For \(\delta=-1\) take the norm-one multipliers of
\(\FF_{q^3}/\FF_q\) in the split subgroup.
For \(\delta=1\) use the norm-one multipliers in
\(\FF_{q^6}/\FF_{q^3}\) of determinant one over
\(\FF_{q^2}\), with Hermitian form
\[
       (v,w)=\Tr_{q^6/q^2}(v\overline{w}),\qquad
                              \overline{w}=w^{q^3}.
\]
The determinant condition on the group of order \(q^3+1\)
gives order \(q^2-q+1\), since the determinant exponent
is \(1+q^2+q^4\). In either case the resulting \(T\)
is the group of fixed points of a maximal torus, of
full rank two. The torus operator on its cocharacter
lattice is \(q c\), with \(c\) a rotation of order
three or six respectively, by the torus order formula.
The rational Weyl group is its cyclic centralizer of
order six in the dihedral group of order twelve.

For an element of prime order \(\nu\) in this torus,
its vector in the cocharacter lattice modulo \(\nu\)
is a nonzero eigenvector of \(c\), of eigenvalue
\(q^{-1}\). No reflection can fix it, since reflection
interchanges the two distinct eigenvalues. No nonidentity
rotation fixes it either, by the orders and
\(\nu\nmid12\). Thus no root vanishes, since otherwise
its reflection would fix the vector. The connected
centralizer is the torus, and every further element
of the centralizer would normalize that torus with
trivial Weyl image. This proves all the centralizer
and normalizer assertions, also at composite orders
by passing to a prime-order power.

It remains to factor a nonidentity multiplier \(t\).
A prime-order power acts irreducibly in the three-dimensional
model by the order of the field size modulo the prime.
Thus \(t\) itself acts irreducibly.
In the split case take \(v\ne0\) and the linear form
\(a\) with \(a(v)=1,\ a(tv)=2,\ a(t^{-1}v)=0\).
The three vectors are independent. Write \(w=tv-v\).
Then \(b=a(1-t^{-1})\) satisfies \(b(v)=1,\ b(w)=0\).
The transvection \(u=1+w b\) takes \(v\) to \(tv\)
and \(a u^{-1}t=a\). Thus \(u^{-1}t\) fixes \(v\)
and acts on the complementary plane \(\ker a\).

In the unitary case choose isotropic \(w\) such that
\(v=(t-1)^{-1}w\) is nonsingular and \((v,w)\ne0\).
Indeed on writing \(s=w\bar w\) we need a nonzero
\(s\in\FF_{q^3}\) of trace zero to \(\FF_q\) such that
\[
      \Tr_{q^3/q}\!\left(\frac{s}{(t-1)(\bar t-1)}\right)
          \ne0,\qquad
      \Tr_{q^6/q^2}\!\left(\frac{s}{t-1}\right)\ne0 .
\]
The first functional is nonzero on that plane since
\(2-t-t^{-1}\notin\FF_q\), by the order of \(t\).
The second is nonzero there since extension of scalars
to \(\FF_{q^2}\) gives the trace-zero plane in
\(\FF_{q^6}\), and \((t-1)^{-1}\notin\FF_{q^2}\).
Two proper subspaces cannot cover the plane.
Now take a norm preimage \(w\). Since \(v+w=tv\),
\((v,w)\) has trace zero to \(\FF_q\), and
\(u(x)=x+(x,w)w/(v,w)\) is a unitary transvection.
Then \(u^{-1}t\) fixes \(v\) and preserves \(v^\perp\).

In either case the determinant-one plane action is
noncentral. A scalar action there would give \(t\)
an eigenline by intersection with the fixed hyperplane
of \(u\). In \(\SL_2(q)\) every noncentral element
is a product of two transvections. Indeed take a vector
independent of its image and a transvection taking it
to its image, as in the split construction. Removing
that factor gives a determinant-one transformation
fixing a vector, hence a transvection or the identity.
A transvection itself splits into two since \(q>2\).
Use \(\SU_2(q)\simeq\SL_2(q)\) in the unitary case,
where nonidentity unipotents again are transvections.
This proves the assertion.
\end{proof}
\section{A column with six constant squares}
\label{G:sec:col}

Apply \cref{sec:local} to the primes dividing \(R\),
with the cyclic centralizer \(T\) of \cref{G:lem:torus}.
Here \(r=6\) and the number of columns is
\[
              N=\sum_{\ell\mid R}(R_\ell-1)/6\ge2 .
\]
Take a prime \(\nu\) with \(R_\nu\ge13\), choosing
\(\nu\ge13\) whenever possible. Use a column
\(V=V^\nu_a\) of charge of additive order \(\nu\).
Thus \(a_\nu=6\nu/(\nu-1)\le7\) in \cref{lem:moment}.
Use \(I,C,\sigma,b\) as in \eqref{eq:shape}. We first
work with \(b=0\) or \(q=3\). In the latter case \(R=13\)
and both charges have prime order. Hence in either case
we may use the star and weights of \eqref{eq:weights}.

\begin{lemma}\label{G:lem:gap}
If \(b=0\) or \(q=3\), there is no nonunit simple of
degree \(h<d\) with \(a_\nu\max(1,(h/R)^6)<d\).
If some \(|c_i|=2\), the same holds with exponent three.
\end{lemma}
\begin{proof}
In the first case there are at most seven positions
and in the second at most four. Use \eqref{eq:gap} with \(|I|\le6\) and \(|I|\le3\),
respectively.
\end{proof}

\begin{lemma}\label{G:lem:lift}
All nonunit constant rows have \(p\mid d_i\).
Consequently \eqref{eq:lift} holds with \(r=6\) and the
moments of \cref{lem:moment} are available without further
hypotheses on the field size.
\end{lemma}
\begin{proof}
For \(q>3\) and \(p\nmid d_i\), apply \cite[Theorem 7.2]{U}
to the orbit of six short roots in the dual description.
These span the root lattice, which is the weight lattice
in this type. Since \(R>12\), every constituent is unipotent.
No nonunit constant row contains the ordinary unit, so
the degrees are divisible by \(p\). For the last statement
one may use the unipotent degree formulas in
\cite[Chapter 13]{Carter}, recalled below. In fact each
degree other than one and \(Q\) is \(q\) times an integer
divided by \(2,3\) or \(6\).

For \(q=3\) we have \(R=13,\ B=448,\ Q=729\).
If \(p\nmid d_i\) then \(s=|c_i|B/d_i\) is integral
and \(s\equiv \sgn(c_i)6\bmod13\) by \eqref{eq:ci}.
Hence \(d_i\le |c_i|448/6\). For \(|c_i|=1\) use
\((13/2)(75/13)^6<729\cdot448\), and for
\(|c_i|=2\) use \((13/2)(150/13)^3<729\cdot448\).
Both contradict \cref{G:lem:gap}.

The torus has split rank zero and \(G\) has rank two.
Apply \eqref{eq:DL} and \cite[Corollary 4.5]{U}.
This includes the situation where two primes supply
respectively only one and two charge orbits.
\end{proof}
\section{The long-root function has fibers of size at most two}
\label{G:sec:cubic}

Put \(X=X_z\). There is a strict inequality
\begin{equation}\label{G:eq:cubic}
                        \mathfrak m_V(X^3)>0 .
\end{equation}
Indeed \cref{G:lem:torus} and \Aref{Proposition 22.1}
give \(X_t\subset X^3\) for every nonidentity element
of the torus. Take a generator \(t\) of the Sylow
\(\nu\)-subgroup. At this label \(\lambda_{X_t}(V)=F(V)(t)>0\).
Indeed the image is \(\Ind_T^G(1-\xi)\), with \(\xi\)
of order \(\nu\) on that factor, so the value is
six minus the nontrivial orbit sum. All contributions
have the same weak sign.

\begin{lemma}\label{G:lem:small}
Let \(H\) be any nonunit simple of degree \(h\le D\)
satisfying
\begin{equation}\label{G:eq:small}
        a_\nu\,\max\big\{(h/R)^4,(D/R)^2(h/R),
                                  (D/R)^2\big\}<d .
\end{equation}
There are seven positions and the six constant coefficients
are signs. Put \(x_i=\lambda_i(X)\).
The seven values \(\lambda_i(H)\) are distinct real numbers,
and \(x\) is a quadratic polynomial in this function.
In particular at most two positions have any given value
of \(x\), including the value at the star. Exactly three
nonunit constant rows have positive sign.
\end{lemma}
\begin{proof}
Write \(y_i=\lambda_i(H+H^*)\). By \eqref{eq:strict}
its value at the unit is the strict maximum.
All monomials in \(x,y\) of degree at most two have
zero moment, as do \(x^2y,xy^2,y^3,y^4\), by \eqref{eq:van}
applied to each word separately before adding the dual.
The moment of \(x^3\) is positive. The values of \(y\)
are at least six in number by Vandermonde inversion.
Let \(U=\langle1,x,y\rangle\) in the space of complex
functions on the positions. Its dimension is three,
as otherwise \(x\) is affine in \(y\). Define \(U^2\)
to be the span of the pairwise pointwise products.
It is orthogonal to \(1,y\) for the nondegenerate form
\((f,g)\mapsto M(fg)\). Consequently \(\dim U^2\le5\).
Since \(U^2\) contains no nonempty proper subset indicator
by the weight property, \Aref{Lemma 22.2} gives
\(\dim U^2\ge 2\dim U-1=5\).
Thus all seven positions occur, the constant coefficients
are signs, and \(\dim U^2=5\).

Pair a relation among \(1,x,y,x^2,xy,y^2\) with \(x\).
The coefficient of \(x^2\) vanishes by \eqref{G:eq:cubic}.
If \(xy\) occurs, express it as a combination of
\(1,x,y,y^2\). Squaring gives \(M(x^2y^2)=0\).
Multiplication of the same expression by \(y^2\)
gives \(M(xy^3)=0\). Thus \(U^2\) would be orthogonal
to \(1,y,y^2\), impossible. The relation therefore
expresses \(x\) as a quadratic in \(y\), with nonzero
leading coefficient. Now \(M(x^2y)=0\) implies
\(M(y^5)=0\), so all seven values of \(y\) are distinct.

The function \(\lambda(H)\) is orthogonal to \(U^2\)
by the same word bounds. Thus it is affine in \(y\).
Its values at the unit and star are real. For the latter,
the constant rows with their coefficients are preserved
as a set by Galois permutations by \Aref{Lemma 8.1} in the form of \cite[Theorems 2.1 and 3.1]{U},
and \(\mathfrak m_V(H)=0\) expresses the star value
as their rational weighted average. More explicitly,
the Galois group permutes the columns, and simultaneous
permutation of the labels preserves their degrees.
The two values are distinct by \eqref{eq:strict}.
It follows that \(\lambda(H)\) is real everywhere.

For \(g_i=(h-\lambda_i(H))/R\), the unit has \(g_0=0\)
and every other \(g_i\) is strictly positive. Applying
the moment to \(\prod_{j\ne i}(T-g_j)\) gives
\begin{equation}\label{G:eq:der}
          W_i\prod_{j\ne i}(g_i-g_j)=M(g^6)>0 ,
\end{equation}
the sign following from the unit. In increasing order of
the \(g_i\) the weights alternate in sign. Removing the
unit and the negative star proves the sign count.
\end{proof}

We record the integral restrictions on this quadratic relation.
Write
\[
 A=g_*,\qquad z_i=A-g_i,\qquad
       Z_i=(x_i-x_*)/R,\qquad Z_*=0 .
\]
The \(g_i,z_i\) are algebraic integers, \(A\) is a
positive rational integer, and \(Z_i\) are rational
integers since \(z\) is conjugate to all its nonidentity
powers. In the next lemma \(z_i\) denotes a number,
whereas \(z\) without a subscript denotes the group element.

\begin{lemma}\label{G:lem:numbers}
In the situation of \cref{G:lem:small}, there are positive
integers \(n,m\) and a positive rational \(v\) such that
\begin{gather}
    M(g^6)=dn,\quad M(Z^3)=dm,\quad n=m v^3,
   \qquad
    v Z_i=z_i(z_i+v Z_0/A-A), \label{G:eq:quad}\\
    n\le a_\nu(h/R)^6/d,\quad m\le a_\nu(D/R)^3/d,\quad
            \prod_{i\in I} z_i=-Qn,\quad n\equiv A^6\bmod R .
                                                        \label{G:eq:n}
\end{gather}
In particular \(A\mid Qn\). If \(H\) is itself a constant
row, then every \(g_i,z_i\) is a rational integer, and
\(\chi_i\) is rational-valued for all \(i\in I\).
\end{lemma}
\begin{proof}
The first nonzero moments have the stated divisibilities
and bounds by \cref{lem:moment}. They are rational
by the Galois permutations of the constant rows, as above.
Write \(Z=a z_i^2+b' z_i\) pointwise, using \(Z_*=0\).
Then \(M(Z^3)=a^3dn\), so \(a>0\), and \(a\) is rational
by \(M(Z z_i^4)=a dn\) and the same Galois argument.
Put \(v=1/a\) and evaluate at the unit.
The product at the star in \eqref{G:eq:der} gives
\(\prod_{i\in I}z_i=-Qn\). The first five power sums
on the six constant positions are zero modulo \(R\)
because \(W_i\equiv1\). Newton's identities give
\begin{equation}\label{G:eq:roots}
       \prod_{i\in I}(T-z_i)\equiv T^6-A^6\bmod R\OO
\end{equation}
since all primes dividing \(R\) exceed six. Compare
constant terms and use \(Q\equiv1\bmod R\).

Finally if a Galois permutation sends the constant row
\(H\) to \(H'\), its degree is unchanged. The functions
\(g(H')\) and \(g(H)\) are proportional, since both are
orthogonal to \(U^2\) by the word bounds, and vanish
at the unit. Their ratio, given by their star values,
is rational and positive. By symmetry
\(g_{H'}(H)=g_H(H')\), so every Galois conjugate of
\(g_H(H)\) is a positive rational multiple of it.
Iteration forces equality.
Since the seven values of \(g(H)\) are distinct, this
equality implies \(H'=H\). Thus \(\lambda_H(j)\) is
rational for every label \(j\). By symmetry
\(\lambda_j(H)\) is rational too. Consequently \(g_i,z_i\)
are rational integers everywhere. Each Galois permutation
preserves the constant positions and must fix each of them,
again by distinctness. Thus all \(\lambda_i(j)\), for
\(i\in I\) and any \(j\), are rational integers.
Equation \eqref{eq:class} in particular shows that each
\(\chi_i\) on \(I\) is a rational-valued ordinary character.
\end{proof}
\section{The positions of largest valuation}\label{G:sec:val}
Assume the hypotheses of \cref{G:lem:small}, with \(H\)
a nonunit constant row. By \cref{G:lem:numbers} all \(z_i\)
are rational integers. Write \(v_p\) for the additive
valuation, and put
\[
  a=v_p(A),\qquad b=\max_{i\in I\setminus\{0\}}v_p(z_i),
  \qquad I_b=\{i\in I\setminus\{0\}:v_p(z_i)=b\},
  \qquad k=|I_b|.
\]
Remember that \(z_*=0,\ z_0=A\). In this section \(b\)
is a valuation, independent of the shift in \eqref{eq:shape},
which is zero.

\begin{lemma}\label{G:lem:top}
We have \(1\le s:=a-b\le f\), where \(q=p^f\). For
\(i\in I_b\) one has
\begin{equation}\label{G:eq:top}
  v_p(d_i)=s-\sum_{\substack{j\in I_b\\ j\ne i}}
                  v_p\big((z_i-z_j)/p^b\big).
\end{equation}
Moreover
\begin{equation}\label{G:eq:topcong}
       \sum_{i\in I_b} W_i\equiv B-1\pmod{p^{s+k+1}}.
\end{equation}
If \(s=f\) the sum \(\sum_{i\in I_b}p^b/z_i\) is
nonzero modulo \(p\), and if \(k=1\) then \(s=f\).
\end{lemma}
\begin{proof}
By \eqref{G:eq:der} and \eqref{G:eq:quad}, the weights satisfy
\[
    W_i P'(z_i)=dn,\qquad
                   P(T)=T\prod_{j\in I}(T-z_j).
\]
Choose \(z_i\) of maximum valuation among the six nonzero
integers. In \(P'(z_i)\) the difference with zero has
valuation \(v_p(z_i)\) and all differences with other
nonzero points have valuations at least their respective
valuations. Thus \(v_p(P'(z_i))\ge v_p(P'(0))\).
As \(W_*=-B\) is prime to \(p\), such a position has weight
prime to \(p\). Only the unit is possible by \cref{G:lem:lift},
so \(a>b\). For \(i\in I_b\), comparison with \(P'(0)\)
now gives \eqref{G:eq:top}. Comparing the derivatives at
\(A\) and zero also gives
\begin{equation}\label{G:eq:prodB}
         B=\prod_{j\in I\setminus\{0\}}(1-A/z_j).
\end{equation}
Every \(A/z_j\) here is divisible by \(p^s\) in
\(\ZZ_{(p)}\) and \(B\equiv1+\delta q\bmod q^2\).
Hence \(s\le f\). Reduction modulo \(p^{s+1}\) gives
both assertions about the extreme cases.

For \eqref{G:eq:topcong} we keep the weights together, so
that a possible close pair of points does not weaken the
congruence. Let \(E=\{*,0\}\cup I_b\), and put
\(P_E(T)=\prod_{i\in E}(T-z_i)\).
If \(E\) contains all the positions, the assertion is
the degree equation. Otherwise \(b\ge1\). By partial fractions,
\[
 \sum_{i\in E}W_i =
 \frac{dn}{\prod_{j\notin E}(-z_j)}
 \sum_{i\in E}\frac{1}{P_E'(z_i)}
                      \prod_{j\notin E}(1-z_i/z_j)^{-1}.
\]
The prefactor has valuation \(a+kb\), by \eqref{G:eq:n}.
Expand the product as a convergent \(p\)-adic power series
in \(z_i\). Its coefficient in degree \(l\) has valuation
at least \(-l(b-1)\), since every outside valuation is
at most \(b-1\). The sums
\[
     \sum_{i\in E}\frac{z_i^l}{P_E'(z_i)}
\]
vanish for \(l<k+1\). For \(l\ge k+1\) they are the
complete homogeneous symmetric polynomials of degree
\(l-k-1\) in the points of \(E\), as follows by expanding
\(1/P_E(T)\) at infinity. Thus their valuations are at
least \(b(l-k-1)\). Every surviving term has valuation
at least
\[
        a+kb-l(b-1)+b(l-k-1)=s+l\ge s+k+1 .
\]
Since \(W_*= -B\) and \(W_0=1\), this is \eqref{G:eq:topcong}.
\end{proof}
\section{The long-root values needed in the argument}\label{G:sec:values}

Write \(\Phi_\epsilon=q^2+\epsilon q+1\) for
\(\epsilon=\pm1\), so \(R=\Phi_{-\delta}\). We use
the generic unipotent degrees of type \(G_2\)
\cite[Chapter 13]{Carter}, also given in
\cite[Appendix B, pp.~62--64]{Craven}. Besides \(1,Q\)
the list is
\begin{equation}\label{G:eq:unips}
\begin{array}{c|c|c}
 &\text{degree}&\text{number}\\ \hline
 A_\epsilon&q(q+\epsilon)^2\Phi_\epsilon/6&1\text{ for each sign}\\
 L_\epsilon&q(q-\epsilon)^2\Phi_\epsilon/2&1\text{ for each sign}\\
 J&q(q^2-1)^2/3&2\\
 P&q\Phi_+\Phi_-/3&2 .
\end{array}
\end{equation}
We use the same notation for characters and degrees, and
denote the two characters of degree \(J\) by \(J_1,J_2\).
These are the nonreal conjugate pair
\(G_2[\theta],G_2[\theta^2]\), with \(\theta\) a primitive
cube root of unity. Indeed \cite[Appendix B.1--B.2]{Craven}
records two nonreal characters among the six unipotent
characters of the principal block for a prime dividing
\(R\). Their degrees are \(1,Q,A_\delta,L_\delta,J,J\).
The principal block is preserved by contragredience, as
is the set of unipotent characters. Only \(J\) repeats in
this list, as follows directly from \eqref{G:eq:unips}.

\begin{lemma}\label{G:lem:decomp}
The trivial parameter on \(T\) gives
\begin{equation}\label{G:eq:decomp}
 R_T^G(1)=1+\mathrm{St}-\delta A_\delta
        +\delta L_\delta+\delta(J_1+J_2).
\end{equation}
\end{lemma}
\begin{proof}
On any nonidentity element of \(T\) a unipotent character
has value equal to its coefficient in \(R_T^G(1)\).
Indeed apply the regular semisimple character formula and
Fourier inversion on \(T\). All nontrivial parameters are
orthogonal to the unipotent series, and the sum over the
normalizer in the character formula counts precisely the
elements of \(T\) in the class. Evaluate at an element of
prime order \(\ell\mid R\). The value is an integer and
is congruent to the degree modulo \(\ell\). Using
\((\delta q)^2\equiv\delta q-1\bmod\ell\) in
\eqref{G:eq:unips}, the six displayed coefficients have
the indicated nonzero residues. The squared norm six
forces all six coefficients and excludes all others.
\end{proof}

\begin{lemma}\label{G:lem:green}
For \(p\ne3\), the varying character in \eqref{eq:lift}
satisfies
\[
    \chi_Y(z)=-(1+\delta q)(q^2-1),\qquad
             x_*/R=-(1+\delta q).
\]
If also \(p\ge5,\ q\ge11\), then
\[
    L_\delta(z)=-\delta q(q-\delta)/2,\qquad
              D\,L_\delta(z)/L_\delta(1)=x_*.
\]
\end{lemma}
\begin{proof}
We first show that every ordinary character \(\rho\)
satisfies
\begin{equation}\label{G:eq:qthree}
                      \rho(1)\equiv\rho(z)\pmod{q^3}.
\end{equation}
Use the unipotent radical of the maximal parabolic whose
Levi has simple root \(\alpha\), the short simple root.
Its center is the highest root group. With \(\beta\) the
long simple root, the other four roots in the radical are
\[
        \beta,\quad\alpha+\beta,\quad
               2\alpha+\beta,\quad 3\alpha+\beta .
\]
The two pairs adding to the highest root have commutator
constants \(1,3\) up to sign \cite{Carter}. Since \(p\ne3\)
they give a nondegenerate commutator pairing on the quotient
of order \(q^4\) at every nontrivial central character.
A simple over such a character vanishes off the center
by conjugation and hence has degree \(q^2\) by orthogonality.
The \(q-1\) nontrivial central characters occur with equal
multiplicity by conjugation in \(G\). Their sum at \(z\)
is \(-1\), proving \eqref{G:eq:qthree}.

All nonidentity powers of \(z\) are conjugate to it, so
all ordinary values there are integers. Write
\(t=\chi_Y(z)/(q^2-1)\). The corresponding class scalar
is \(Rt\), an algebraic integer. As \((q^2-1,R)=1\)
this makes \(t\) an integer. All \((R-1)/6\) irreducibles
from nontrivial parameters of \(T\) have the same value as \(\chi_Y\)
at \(z\) by the unipotent value formula
\cite[Chapter 7]{Carter}. Ordinary column orthogonality
and \(|C_G(z)|=q^6(q^2-1)\) give
\[
 |t|\le\frac{q^3}{\sqrt{(q^2-1)(R-1)/6}}<4q .
\]
By \eqref{G:eq:qthree}, \(t\equiv(q^2-1)\Phi_\delta
\equiv-1-\delta q\bmod q^3\). Since \(q\ge4\), this fixes
\(t\), giving both assertions in the first display.

Assume now \(p\ge5,\ q\ge11\). For either \(J_j\) let
\(t'=3J_j(z)/(q(q^2-1))\). The class scalar
\(\Phi_+\Phi_-t'\) is integral, and
\((\Phi_+\Phi_-,q(q^2-1))=(3,q^2-1)\). Thus \(3t'\)
is an integer. Equation \eqref{G:eq:qthree} and column
orthogonality give
\[
   3t'\equiv -3\pmod{q^2},\qquad
   |3t'|\le 9q^2/\sqrt{q^2-1}<q^2-3 .
\]
Consequently \(t'=-1\). Evaluate \eqref{G:eq:decomp}
at \(z\), using \(R_T^G(1)(z)=\chi_Y(z)\),
\(\mathrm{St}(z)=0\), and the two values just found.
Using \eqref{G:eq:qthree} for \(L_\delta\), we obtain
\[
  A_\delta(z)=q(q+\delta)(2q+\delta)/6+q^3 N,\qquad
  L_\delta(z)=-\delta q(q-\delta)/2+q^3 N
\]
with the same integer \(N\). The corresponding integral
class scalars are
\[
  \frac{6(q-\delta)R}{q(q+\delta)}A_\delta(z),\qquad
  \frac{2(q+\delta)R}{q(q-\delta)}L_\delta(z).
\]
The contributions independent of \(N\) are integral.
Since \(3\nmid q+\delta\) and \((R,q^2-1)=1\), both
\(q+\delta\) and \(q-\delta\) divide \(4N\).
Thus \(q^2-1\mid8N\). But \(|L_\delta(z)|\le
q^3\sqrt{q^2-1}\) implies \(|N|<q+1\), giving \(N=0\).
The second class scalar is now \(-R(1+\delta q)\).
\end{proof}
\section{The degree equation}\label{G:sec:leading}
For a nonunit constant row put \(u_i=(d_i)_p\). From
\eqref{eq:ci} and \(B\equiv6\bmod R\) we obtain
\begin{equation}\label{G:eq:sdiv}
   s_i=\frac{|c_i|B u_i}{d_i}\in\ZZ_{>0},\qquad
   s_i\mid |c_i|B,\qquad
   s_i\equiv\sgn(c_i)6u_i\bmod R .
\end{equation}
Since \(B\equiv1+\delta q\bmod q^2\), \eqref{eq:lift}
gives at least one nonunit constant row with
\((|c_i|)_p u_i\le q\).

\begin{lemma}\label{G:lem:signs}
All constant coefficients are signs.
\end{lemma}
\begin{proof}
Otherwise there are just two nonunit constant rows with
absolute coefficients one and two. Choose one with
\((|c_i|)_p u_i\le q\). The cubic bound of
\cref{G:lem:gap} applies.

For \(q\ge8\) one has \(s_i\ge R-6q\), since \(R>6q\)
and \((s_i)_p=(|c_i|)_p<(6u_i)_p\) rules out \(s_i=6u_i\).
Thus \(d_i\le2qB/(R-6q)\). For \(q\ge11\) one has
\(R>9q^2/10,\ R-6q>R/2,\ 4q^6/5<B<11q^6/10\),
giving \(d_i/R<(11/2)q^3\). For \(q\ge13\) this gives
\(7(d_i/R)^3<d\). At \(q=11\) we have \(R>q^2,\ B<q^6\),
giving \(d_i/R<4q^3\) and the same contradiction.
For \(q=8,9\) one has \(a_\nu\le13/2\), and
\[
  \frac{13}{2}\left(\frac{2qB}{R(R-6q)}\right)^3<q^6B
\]
using \((R,B)=(73,63^2\cdot57),(91,80^2\cdot73)\),
respectively. This excludes \(q\ge8\).

For \(q=3\), \(s_i\equiv\pm5\bmod13\), so \(s_i\ge8\)
since \(5\nmid2B\). Hence \(d_i\le336\), contrary to
\((13/2)(336/13)^3<729\cdot448\) and \cref{G:lem:gap}.

For \(q=4\) we have \(B=4725\). The cubic bound excludes
\(d_i\le1800\), since \((13/2)(1800/13)^3<4096\cdot4725\).
The row with absolute coefficient one cannot have
\(2\)-part two, since the other weight and \(B-1\) are
multiples of four. Thus either that row has \(2\)-part
four or the other has \(2\)-part two. In the former case
\(s_i\equiv\pm2\bmod13\) is odd and divides \(4725\),
so it is at least fifteen. In the latter case it has
\(2\)-part two and reduces to \(\pm1\), so it is at
least fourteen. Both degree bounds are below \(1800\).

For \(q=5,7\), at any row with \(u_i=q\) one has
\(s_i=1\) or \(s_i\ge6q\), since \(R=6q+1\).
The latter gives \(d_i\le B/3\), excluded by the cubic
bound. In the former \(W_i=-c_i^2qB\). Reducing
\eqref{eq:lift} modulo \(q^2\) gives
\(-\sum_{u_i=q}c_i^2\equiv\delta\bmod q\).
The sum of squares is at most five, excluding \(q=7\).
For \(q=5\) only the row of absolute coefficient one
can have \(u_i=q\). The other weight would be \(6B-1\),
an odd number, impossible.
\end{proof}

\begin{lemma}\label{G:lem:low}
Let \(q\ge8\). If \(u_i\le q\) at a nonunit constant row,
then
\[
         (\chi_i,c_i)=(A_\delta,-\delta)
                  \quad\text{or}\quad (L_\delta,\delta).
\]
In both cases \(H=i\) satisfies \eqref{G:eq:small}.
\end{lemma}
\begin{proof}
Apply \cite[Theorem 7.2]{U} to the orbit of six short
roots in the dual group. For \(q\ge11\) their values
on every parameter attached to \(\chi_i\) are one, since
\(R>12q\). For \(q=8,9\) their orders have least common
multiple \(e\le R/(R-6u_i)<3\). In characteristic two
these orders are odd. If \(q=9\) and \(e=2\), the same
theorem gives a weighted mean \(R/u_i\ge91/9\) of the
differences between six and the sums of the six root
values. But the short roots consist of three roots summing
to zero and their negatives. At most four values can be
\(-1\), so each difference is at most eight. Thus in all
cases the parameters are trivial, since these roots span
the character lattice. Every constituent is unipotent.

Write \(h=d_i,\ c=c_i,\ u=u_i,\ s=s_i\). Then
\(s=lR+6cu\) with \(l\ge1\), by \(R>6u\) and
\(p\nmid s\). We have \(h=uB/s\le qB/(R-6q)<Q\), since
\(R-6q>2q\) and \(B<2q^6\). There is no Steinberg
constituent. Thus \(6h/q\) is a sum of monic palindromic
quartics, counting each polynomial with its multiplier
from \eqref{G:eq:unips}. Write \(L\) for their number and
\(P_0\) for their mean. Then
\[
  (q-1)^2\Phi_-\le P_0\le(q+1)^2\Phi_+,\qquad
           s LP_0=tB,\quad t=6u/q\in\ZZ .
\]
Indeed \(q\mid6h\). Also \(t\le6\), and reduction
modulo \(q\) gives \(lL\equiv t\bmod q\).

We show \(lL=t\). We have
\[
    \frac{lL}{t}\le
       \frac{(q+1)^2\Phi_\delta}{(R-6u/l)\Phi_-}.
\]
If \(q\ge11\), replace \(R-6u/l\) by \(R/2\).
For \(\delta=-1\) the resulting bound is less than \(11/5\).
For \(\delta=1\) it is less than three by \(q\ge13\).
In both cases \(lL<t+q\). For \(q=8,9\) we have
\(\delta=-1\). If \(l\ge2\) or \(u<q\), the bound is at
most \((q+1)^2/(q-1)^2<2\), which suffices. The same
conclusion holds for \(l=1,\ u=q,\ c=1\) by using
\(R+6q\) in the denominator. For \(l=1,\ u=q,\ c=-1\)
we would have \(s=25,37\), respectively, neither dividing
the corresponding \(B\). Consequently
\begin{equation}\label{G:eq:mean}
                  B=(R+cLq)P_0,\qquad s=l(R+cLq).
\end{equation}
In particular \(R+cLq\) divides \(B\).

The bounds on \(P_0\) give \(L\le1\) for \(c=-\delta\)
and \(L\le5+6\delta q/R<6\) for \(c=\delta\).
Indeed for \(\delta=1\) they read
\[
     (q-1)^2\le R+cLq\le(q+1)^2\Phi_+/\Phi_- .
\]
For \(\delta=-1\) the lower and upper bounds are
\((q-1)^2\Phi_-/\Phi_+\) and \((q+1)^2\), respectively.
Since \(L\mid t\mid6\), this leaves \(L=1,2,3\).
For \(c=\delta,\ L=1\) we would have \(q^2+1\mid B\),
whereas \(B\equiv4\delta q\bmod q^2+1\).

For \(c=-\delta,\ L=1\) formula \eqref{G:eq:mean} gives
degree \(A_\delta\). For \(c=\delta,\ L=2,3\) it gives
\(J,L_\delta\), respectively. We check possible sums of
unipotent degrees. The individual monic quartics have the form
\(q^4+a(q^3+q)+bq^2+1\), with
\((a,b)=(3\epsilon,4),(-\epsilon,0),(0,-2),(0,1)\)
for \(A_\epsilon,L_\epsilon,J,P\). Equality of two sums
of the same length at \(q\) implies equality of both
coefficient sums, since the difference of the \(b\)-sums
has absolute value at most eighteen and is divisible by
\(q^2+1\). Thus \(L=1\) gives the single character
\(A_\delta\), and \(L=2\) gives a single \(J_j\).
At \(L=3\) the only alternative to \(L_\delta\) is
\(A_{-\delta}+J_j\).

All three degrees are at most \(Rq^3/2\). For \(L_\delta\)
use \((q-\delta)^2\Phi_\delta=Rq^2-(q^2+\delta q-1)\).
For the other two the inequality follows directly from
\eqref{G:eq:unips}. Thus \eqref{G:eq:small} holds, since
\(D<q^6,\ R>9q^2/10,\ B>4q^6/5\), and
\[
     7/16<4/5,\qquad 7/(2q)<(9/10)^2(4/5).
\]
By \cref{G:lem:numbers} the ordinary character \(\chi_i\)
is rational-valued. Neither a single \(J_j\) nor
\(A_{-\delta}+J_j\) is real-valued. Indeed complex
conjugation interchanges \(J_1,J_2\). This proves the lemma.
\end{proof}

\begin{proposition}\label{G:prop:most}
The conclusion of \cref{G:goal} holds for \(q\ge8\).
\end{proposition}
\begin{proof}
Take as \(H\) a nonunit constant row with \(u_i\le q\),
which exists by the degree equation. By \cref{G:lem:low}
we may apply \cref{G:lem:top}. For \(i\in I_b\),
\eqref{G:eq:top} gives \(u_i\le p^s\le q\). Write \(x,y\)
for the numbers of \(A_\delta,L_\delta\) there,
respectively. Then \(k=x+y\), and
\[
         0\le x,y\le2,\qquad f-v_p(6)\le s\le f .
\]
The multiplicity bounds follow from \eqref{eq:class} and
the bound on fibers in \cref{G:lem:small}. The lower bound
on \(s\) follows from the degrees in \eqref{G:eq:unips}.

If \(p=2\) both degrees have \(2\)-part \(q/2\).
The case \(k=1\) forces \(s=f\), contrary to \eqref{G:eq:top}.
For \(k\ge2\) the \(k\) odd integers \(z_i/2^b\) are
congruent modulo two. Thus
\(f-1\le s-(k-1)\), forcing \(k=2,\ s=f\).
The sum of the reciprocals of two odd integers vanishes
modulo two, contrary to \cref{G:lem:top}.

Assume \(p\) odd. Multiply \eqref{G:eq:topcong} by
\(6\delta/q\) and use \(B\equiv1+\delta q\bmod q^2\).
The result is
\[
               -x+3y\equiv6\pmod{p^{\min(f,k+1)}} .
\]
The modulus is at least nine since \(q\ge8\) is odd.
The left side lies between \(-2\) and six, giving
\(x=0,\ y=2\). If \(p=3\), the two degrees have
\(3\)-part \(q\), so \eqref{G:eq:top} requires \(s=f\)
and two distinct nonzero residues of \(z_i/3^b\)
modulo three. Their reciprocals again sum to zero.
If \(p\ge5\), then \(q\ge11\), and \cref{G:lem:green}
gives \(x_i=x_*\) at both positions. The fiber containing
the star has at least three members, the last contradiction.
\end{proof}
\section{The remaining small fields}\label{G:sec:fields}
We now have \(q=3,4,5,7\). First consider \(4,5,7\).

If \(d_i<B\), the identity
\(\langle\chi_i,R_T^G(1)-\chi_Y\rangle=c_i\)
of \eqref{eq:pair} and \eqref{eq:DL} forces the occurrence of at
least one unipotent character of sign \(c_i\) in
\(R_T^G(1)\). We have identified this induction in
\cref{G:lem:decomp}. Neither the unit nor a constituent
larger than \(d_i\) can occur. In particular a positive row
has degree at least \(J\) if \(\delta=1\) and at least
\(A_\delta\) if \(\delta=-1\). A negative row has degree
at least \(A_\delta\) if \(\delta=1\) and at least \(J\)
otherwise. These lower bounds hold also for \(d_i\ge B\).

Here are the resulting low field parts, obtained from
\eqref{G:eq:sdiv}. We give the elementary divisor details
so that no list of character values or group computation
is needed.
\begin{equation}\label{G:eq:fields}
\begin{array}{c|r|r|l}
 q&R&B& (u_i,W_i)\text{ with }u_i\le q\\ \hline
 4&13&3^3 5^2 7&(2,-350),(2,378),(2,-9450),(4,300),(4,-1260)\\
 5&31&2^6 3^3 7&(5,-960),(5,-1890),(5,-60480)\\
 7&43&2^8 3^3 19&(7,-4256),(7,5376),(7,7182),(7,-7B)\\
\end{array}
\end{equation}
\begin{proof}[Verification of \eqref{G:eq:fields}]
For \(q=4\), write \(d_i=2^j 3^a 5^b 7^c\).
The congruences \(3=2^4,\ 5=2^{-3},\ 7=2^{-1}\)
modulo thirteen give \(j\equiv c+3b-4a\bmod6\),
with sign positive exactly for congruence modulo twelve.
For odd \(j\) the pairs \((b,c)\) are \((0,1),(2,1),(1,0)\),
and for even \(j\) interchange zero and one in the
second entry. Taking \(j=1,2\), the upper exponents
\(3,2,1\) and the degree bounds above gives the first line.

For the remaining two fields we give the bounds on \(s_i\),
listing the positive and negative signs in that order.
These bounds are \(u_i B\) divided by the respective
lower degree bounds.
\begin{itemize}
\item For \(q=5\) the bounds are \(216,63\).
For the positive sign the residues \(-1\bmod31\) give the numbers
\(30,61,92,123,154,185\), none dividing \(B\).
The negative sign gives \(1,32,63\).
\item For \(q=7\) the bounds are \(171,216\).
From \(42,85,128,171\) retain \(128,171\).
From \(1,44,87,130,173,216\) retain \(1,216\).
\end{itemize}
Substituting \(W_i=c_i u_iB/s_i\) proves the claims.
\end{proof}
\begin{proposition}\label{G:prop:oddsmall}
The conclusion of \cref{G:goal} holds for \(q=3,7\).
At \(q=4,5\), every row in \eqref{G:eq:fields} has
weight in \(\{-1260,-9450\}\) and \(\{-60480\}\),
respectively, if the center is simple.
\end{proposition}
\begin{proof}
For \(q=3\) choose a nonunit constant row with \(u_i=3\).
As in the proof of \cref{G:lem:signs}, \(s_i\ge8\), hence
\(h=d_i\le168\). The smallness condition \eqref{G:eq:small}
follows from
\[
    (13/2)\max\{(168/13)^4,56^2(168/13)\}<729\cdot448.
\]
At \(q=4,5,7\) suppose there is a nonunit constant row
of one of the degrees, respectively,
\[
     \{300,350,378\},\qquad
     \{960,1890\},\qquad
     \{4256,5376,7182\}.
\]
Take that row as \(H\). At \(q=4\) use \(h/R<30\),
\(D/R=315\) and \((13/2)315^2\cdot30<d\).
At \(q=5,7\) we have \(h\le Rq^3/2\),
\(B/q^6>7/10\) and \((R/q^2)^2 B/q^6>13/(4q)\).
For the last bound use \(R>q^2\) at five and
\(R>6q^2/7,\ B/q^6>(48/49)^2\) at seven.
These inequalities give \eqref{G:eq:small} since
\(a_\nu\le13/2\) and \(D<q^6\).

Use \cref{G:lem:top} in all four cases. If \(q=p\) is odd,
\(0<A<2h/R<q^3\), so \(a\le2\), \(b\le1\).
From \eqref{G:eq:n},
\[
    6\le 6+v_p(n)=a+\sum_{i\in I\setminus\{0\}}v_p(z_i)
                                                       \le a+5b .
\]
Hence \(a=2,\ b=1,\ k\ge4\). Equation \eqref{G:eq:top}
makes \(u_i=p\) at all \(k\) positions, with pairwise
distinct nonzero residues of \(z_i/p\) modulo \(p\).
This excludes \(q=3\). At \(q=5\) all these weights
are negative, impossible by \cref{G:lem:small}.

Consider \(q=7\). Of the weights in \eqref{G:eq:fields}
the one of degree \(7B\) has residue \(21896\)
modulo \(Q=117649\). If \(k=5\) their sum cannot
reach \(B-1=131327\), since each is at most \(7182\).
If \(k=4\), the remaining position \(j\) has \(v_7(z_j)=0\).
Its derivative \(P'(z_j)\), in the notation of
\cref{G:lem:top}, is a unit at seven. Thus \(Q\mid W_j\).
Replace every \(-7B\) among the four weights by \(21896\).
Their new sum is congruent to \(13678\bmod Q\), and lies
between \(-4\cdot4256\) and \(4\cdot21896\), so equals
\(13678\). Two occurrences of \(21896\) are too many.
With one occurrence the other three must sum to \(-8218\).
They are either all \(-4256\) or sum to at least \(-3136\).
With no occurrence the original sum is \(13678\), so
\(W_j=Q\), excluded by \eqref{eq:strict}. Finally, if
none of the three indicated degrees occurs at seven,
all rows with \(u_i=7\) have weight \(-7B\). Dividing the
nonunit degree equation by seven and reducing modulo seven,
their number is \(-1\bmod7\), impossible for five rows.

It remains to exclude the three indicated degrees at four.
Now \(f=2\) and \(A<59\), so \(a\le5\).
If \(k\ge2\), congruence of all \(z_i/2^b\) on \(I_b\)
modulo two gives \(1\le s-(k-1)\), forcing \(k=2,\ s=2\).
This contradicts the reciprocal sum in \cref{G:lem:top}.
Thus \(k=1,\ s=2\). The four smaller valuations are
at most \(a-3\), giving
\[
    12+v_2(n)\le a+(a-2)+4(a-3)=6a-14 .
\]
Hence \(a=5,\ A=32\), and \(v_2(n)\le4\).
But \eqref{G:eq:n} gives \(m\le10,\ n<206\) from
\[
      \frac{13}{2d}\,315^3<11,\qquad
      \frac{13}{2d}\,(378/13)^6<206 .
\]
Also \(n\equiv32^6\equiv-1\bmod13\). Since \(n/m\)
is a rational cube, write \(n=c t^3\) with \(c\)
the common cube-free part of \(m,n\). Then \(c\le10\)
and \(1\le t\le5\). The five cubes reduce to
\(1,8,1,-1,8\) modulo thirteen. The first and third
would require \(c\equiv12\), and the second and fifth
would require \(c=8\), which is not cube-free.
Thus \(t=4,\ c=1\), giving \(v_2(n)=6\), a contradiction.
\end{proof}
\section{An additional congruence at the field prime}
\label{G:sec:prime}

We finish the fields of orders four and five.
In both \(R\) is prime. We need the following
local fact. Use \(E\) for the principal geometric block
at \(p\), at a fixed place, that is, the columns where
the fusion characters reduce to degree.
\begin{lemma}\label{G:lem:outside}
The position \(Y\) is in \(E\). The weights of the
constant rows outside \(E\) sum to a multiple of \(Q\).
For a nonunit constant row \(i\) put \(d_i=u_i e_i\).
Then \(e_i\mid B\) and
\begin{equation}\label{G:eq:h}
 \lambda_i(Y)=B(1-R k_i/e_i),\qquad
 \lambda_Y(i)=d_i-R u_i k_i,\qquad
              0<k_i<2e_i/R,\quad k_i\in\ZZ .
\end{equation}
On \(E\), \(p\mid k_i\). Off \(E\) one has
\(\lambda_Y(i)=c_i Q\), so in particular \(d_i>Q\).
\end{lemma}
\begin{proof}
Write \(U,W\) for the local Weyl matrices at \(p,R\).
The columns \(V_a\) at \(R\) are fixed by \(U\).
Indeed they are in the local subrepresentation generated
by the \(X_t,\ 1\ne t\in T\) at \(R\)
\Aref{\S8}, with the extension of \cite[Theorem 2.1]{U}.
Here \(d_{X_t}=d\), so the other local groups fix the
generators by \Aref{Lemma 3.1} and commute with the
action at \(R\). The same applies to the entire
generated subspace. By \Aref{Lemma 3.2} the coordinate
projection to \(E\) commutes with \(U\).
An integral vector fixed by \(U\) has degree divisible
by \(Q\), since its transform by \(S\) equals its
transform by the complementary matrix, integral at \(p\).
Apply this to the projections of \(V_a\) to \(E\)
and its complement. Only the unit and the varying
position have degree prime to \(p\), proving the first
two assertions.

Since \(d_i\mid d\) but \(d_i\ne d\) by \(d\equiv6\bmod R\),
the eigenvalues \(\lambda_{Y_a}(i)\) agree for all \(a\).
Indeed \(\lambda_i(V_a)=0\) for every charge here by
\cite[Proposition 4.3]{U}. The common value is a rational
integer by the Galois permutations and is congruent to
\(d_i\) modulo \(R\) by the star congruence.
Symmetry gives \(u_i\mid\lambda_Y(i)\), so strictness
gives \eqref{G:eq:h}. The principal block congruence for
\(\lambda_i(Y)\) gives \(p\mid k_i\) on \(E\).

For the last assertion the orthogonal complement in
the principal block at \(R\) of the generated subspace
above is fixed by \(W\). This is the fixed subspace
argument of \Aref{\S8}, since the nontrivial local
twists are exhausted there. The projection of \(e_Y\),
for \(Y=Y_a\), onto the generated subspace is
\[
                       -V_a+\frac6R\sum_b V_b.
\]
This follows from the Gram matrix and disjointness
from the signed positions. The \(W\)-images of the
columns have zero component on the constant rows by
\Aref{(8.3)}. Hence \((W e_Y)_i=c_i/R\) there.
All local groups away from \(p,R\) fix \(e_Y\), since
its codegree is \(RQ\). Also \(U\) fixes \((W-1)e_Y\),
which is in the generated subspace. Therefore
\(S e_Y=Ue_Y+(W-1)e_Y\). Off \(E\) the first term
vanishes, giving \(\lambda_Y(i)=c_i Q\).
\end{proof}

\subsection{Five}

By \cref{G:prop:oddsmall}, at field part five the only possibility is
\(-60480\). There is exactly one such row since dividing the nonunit
degree equation by five and reducing modulo five gives
one modulo five for their number among five positions.
This leaves \(6B-1=72575\) for the other four.
At \(u_i=25\) we must have \(e_i\ge78\). Indeed otherwise
\(d_i<Q\), so \cref{G:lem:outside} requires a positive
multiple of five strictly below \(2e_i/31<5\).
Thus \(s_i=B/e_i<157\), with \(s_i\equiv\pm5\bmod31\).
The only possibility is \(36\), giving weight \(-8400\).
Indeed the other possible residues in that range give
\(5,26,57,67,88,98,119,129,150\), none divisors.
Divide the remaining sum by \(25\) and reduce modulo
five. Each such weight gives \(-336\) and the sum
is \(2903\), so exactly two of the four rows have
this weight.

The last two weights sum to \(89375=125\cdot715\).
Divide them by \(125\), which is one modulo \(31\).
If both quotients are prime to five, the odd one is
a signed divisor of \(3^3\cdot7\) congruent to one
modulo \(31\). Hence it is one or \(63\), by the powers
\(1,3,9,27\) and their multiples by seven.
One violates \cref{G:lem:gap}, and \(715-63=652\)
has prime factor \(163\). Otherwise both quotients
are divisible by five. Divide by five again. The sum
is now \(143\), with both terms congruent to \(-6\)
modulo \(31\). The odd one is \(5^j\) times a signed
divisor of \(3^3\cdot7\), \(0\le j\le2\). The signed
divisor must reduce to \(-6,5,1\), respectively, so only
\(j=2\) and divisor one or \(63\) work. The other term
is then \(118\) or \(-1432\), with prime factor \(59\)
or \(179\). This excludes the field of five elements.
\section{The remaining weights over four elements}
\label{G:sec:four}

We now have \(q=4,\ R=13,\ B=4725,\ Q=4096\)
and none of the degrees \(300,350,378\).
By \eqref{G:eq:fields} and the lower bounds before it
every nonunit constant degree exceeds \(390\).
Indeed any remaining such degree in \([300,390]\) must
be \(2^j e\) with \(j\ge3\) and \(e\mid4725\).
The only candidates are \(8\cdot45,\ 16\cdot21,\ 64\cdot5\)
and \(128\cdot3\). None is \(1\) or \(-1\) modulo thirteen.

Write \(W_i=c_i d_i\) for the five nonunit constant
weights. In particular
\begin{equation}\label{G:eq:fourweights}
  \sum W_i=4724,\quad W_i\equiv1\bmod13,\quad
       390<|W_i|,\qquad
  W_i=\pm 2^j e,\quad 1\le j\le12,\quad e\mid 4725.
\end{equation}
If \(e<13\), \eqref{G:eq:h} forces \(e=7,9\) and
\(k_i=1\), so \cref{G:lem:outside} leaves just \(W_i=-9216\).
This weight must be outside \(E\).

\subsection{Using the column at seven}\label{G:sec:cross}
We first exploit a second torus, which will force one
of the five weights or a particular pair.
For this paragraph write \(V\) for either column at thirteen.
The normalizer at seven is transitive on the six nontrivial
characters, so the several-column statements of
\cref{sec:local} are unnecessary at that prime.

\begin{lemma}\label{G:lem:cross}
Among the five nonunit constant rows there is a weight
\(5760\), or both \(-19200,-3600\) occur.
\end{lemma}
\begin{proof}
The other torus in the proof of \cref{G:lem:torus} is
the split-subsystem torus \(T'\) of order \(21\).
Its subgroup of order seven is Sylow. The nonidentity
elements of that subgroup have centralizer \(T'\)
by the same reflection argument, and the normalizer
acts with order six. Put \(d'=[G:T']=2^{12}3^2 5^2 13\)
and fix a generator \(t\) of the Sylow subgroup.

By \cite[Theorem 3.1]{U} we have one column \(V'\)
at seven. It has squared norm seven, coefficient one at
the unit and support of degrees prime to seven.
Write \(W=S_7\) for the local Weyl matrix. By \Aref{(8.3)}
in the extension of \cite[Theorem 3.1]{U}, \(W V'\)
is supported at the signed positions, all of degree
\(d'\). On the other hand \(W V=V\). Indeed the column
at thirteen is in the subspace generated under the
local action there by the canonical labels of elements
of order thirteen, by \Aref{\S8} and
\cite[Theorem 2.1]{U}. These generators have degree
divisible by seven and are fixed by the local group
at seven by \Aref{Lemma 3.1}. The two actions commute.
None of the degrees in \(V\) is \(d'\), since all are
prime to thirteen. Hence
\[
             \langle V,V'\rangle=\langle V,W V'\rangle=0 .
\]
There must be a common nonunit position. Its degree
is prime to seven, excluding the varying position of
degree \(4725\).

Let \(b_i=V'(i)\) there, so \(0<|b_i|\le2\).
By \cite[Theorem 3.1]{U}, \(d_i\equiv b_i\bmod7\).
We explain also the divisor \(d_i\mid b_i d'\) since
there is no second column at seven. The complementary
Weyl matrix \(S_{7'}\) has a block at \(X_t\) meeting
the principal block at seven only in \(X_t\), and its
\(X_t,X_t\) entry is \(1/3\). This is \Aref{Theorem 9.1}
as extended by \cite[Theorem 3.1]{U}. Since \(i\) is
in the principal block,
\[
  \chi_i(t)=21 S_{X_t,i}=7W_{X_t,i}=b_i .
\]
For the last equality use the Fourier coefficient in the
proof of \Aref{Lemma 12.2}. The single nontrivial orbit
sum at \(t\) equals \(-1\), so the coefficient is
\(-b_i(-1)\). Equivalently use \(W(e_0+e_{X_t})=e_0+e_{X_t}\)
and \Aref{(8.2)} at \(i\), where \(7W_{i0}=-b_i\)
since \(W^2e_0=e_0\). Now \(\lambda_i(X_t)=d'b_i/d_i\)
is integral. This proves the divisor, hence \(27\nmid d_i\).
Since \(W_i=\pm d_i\), its contribution \(c_i b_i\)
to the inner product is congruent to \(W_i\) modulo seven
and has absolute value one or two.

The narrow restrictions on a common position will allow us to
use just a few divisors of \(B\). Recall that for
\(e=3^a5^b7^c\) the possible sign of \(2^j e\) is given by
\[
   j\equiv c+3b-4a\bmod6,
   \qquad \text{positive exactly for congruence modulo twelve}.
\]
Here \(0\le a\le3,\ 0\le b\le2,\ 0\le c\le1\).
Indeed the powers of two giving \(3,5,7\) modulo thirteen
have exponents \(4,-3,-1\), respectively.
On a common position \(c=0,\ a\le2\). Thus
\(e\) is \(9,15,45,25,75\) or \(225\), using also the
restriction for \(e<13\). This gives the following possibilities.
\[
 \begin{array}{r|r|r}
 e&W_i&W_i\bmod7\\ \hline
 9&-9216&3\\
 15&-480,\ 30720&3,\ -3\\
 25&1600,\ -102400&-3,\ 3\\
 45&5760&-1\\
 75&-19200&1\\
 225&-3600,\ 57600&-2,\ -3
 \end{array}
\]
We used \eqref{G:eq:fourweights} and the exclusion of \(300\).
Consequently the only possible contributions
\(c_i b_i\) to the inner product off the unit are
\(-1,1,-2\), from \(5760,-19200,-3600\), respectively.
Their sum must be \(-1\). Thus there is a weight \(5760\)
or both \(-19200,-3600\) occur.
\end{proof}

\begin{lemma}\label{G:lem:fourlists}
Up to order the five nonunit constant weights are
\begin{equation}\label{G:eq:two}
       -1260,\quad 2016,\quad 22400,\quad -24192,\quad 5760 .
\end{equation}
\end{lemma}
\begin{proof}
The same exponent congruence without the common position
restriction gives the following possibilities for small \(j\).
\begin{equation}\label{G:eq:small2}
\begin{array}{c|l}
 j & W_i\\ \hline
 1 & -9450\\
 2 & -1260\\
 3 & 1080,\ 4200\\
 4 & -3600,\ 560,\ 15120\\
 5 & -480,\ 2016,\ -50400
\end{array}
\end{equation}
For the first two lines use \cref{G:prop:oddsmall}.
For the other lines \(j\) fixes the parity of \(b+c\)
and then \(a\) is determined modulo three. We use the
same test once more with \(a=0,\ j\ge6\), which gives
\begin{equation}\label{G:eq:at3}
          3\nmid W_i\quad\Longrightarrow\quad
           W_i/64\in\{25,350,-560,-1600\}
                   \qquad (j\ge6).
\end{equation}

Let \(m,l\) be the counts at \(j=1,2\). Reduction
of the sum \(4724\) modulo eight gives \(m\) even and
\(m/2+l\) odd. At least one position is common, by
\cref{G:lem:cross}. Thus \((m,l)=(2,2),(0,3),(2,0)\) or
\((0,1)\).
In the first case the last weight \(26144\) cannot be
common. In the second the remaining pair must sum to
\(8504\), forcing \(5760\) and \(2744\), impossible
since \(7^3\mid2744\).
In the third the remaining three sum to \(23624\).
At least one has \(j=3\) by reduction modulo sixteen.
The option \(-19200,-3600\) leaves too much. With
\(5760\) and either value at \(j=3\), the last odd part
is \(1049\) or \(427\), neither dividing \(B\).

Thus \(m=0,\ l=1\), leaving four weights of sum \(5984\).
If they include \(-19200,-3600\), the remaining pair
sums to \(28784\), of 2-part sixteen. Two terms at \(j=3\)
are too small, so one has \(j=4\). Subtracting the three
possibilities in order leaves odd parts \(253,441,427\),
none dividing \(B\).

We therefore have \(5760\), leaving three weights
of sum \(224\). There are zero or two at \(j=3\).
With two the remaining odd parts are \(121,79,511\).
With none there are zero or two at \(j=4\). Two give
remaining odd parts \(29,51,353,7,483,469\). Of these
two lists only seven divides \(B\), and we already
excluded \(e=7\) by \cref{G:lem:outside}.
Hence all three have \(j\ge5\), with an odd number at
\(j=5\). They cannot all have \(j=5\) since \(3\nmid224\).
Subtract the one such term and divide by \(64\).
The last two quotients have sum \(11,-28\) or \(791\),
in the order of \eqref{G:eq:small2}. At least one is
in \eqref{G:eq:at3}. Subtracting its four possible values
leaves, respectively,
\[
 \begin{array}{rrrr}
 -14&-339&571&1611\\
 -53&-378&532&1572\\
 766&441&1351&2391 .
 \end{array}
\]
Again the odd part must divide \(B=3^3 5^2 7\) and
cannot be seven. Only \(-378\) remains, paired with
\(350\) after subtracting \(2016\). Restoring the
factors gives \eqref{G:eq:two}.
\end{proof}

\subsection{The remaining five degrees}

Use the weights in \eqref{G:eq:two} as names for the rows.
In this subsection \(P=-1260,\ J=2016\) denote the first two rows.
By \cref{G:lem:green} we have \(\lambda_Y(X)/13=-5\).
The constant degrees are distinct. Since the Galois
permutations preserve these rows as a set, preserving
degrees, all eigenvalues there are rational integers.
For any simple \(H\) of degree less than \(d\), the
varying eigenvalue is rational integral as well, by
the same column argument as in \cref{G:lem:outside}.
For such a test put
\[
    t_i(H)=\frac{d_H-\lambda_i(H)}{13},\qquad
    t_*(H)=\frac{d_H-\lambda_Y(H)}{13}.
\]
These are integers by the congruences in \cref{sec:local}.
They vanish at the unit position. Applying \eqref{eq:div}
to \((d_H e_0-H)^b\), using that thirteen is odd, gives
\begin{equation}\label{G:eq:pow2}
      \sum_{i\in I} W_i t_i(H)^b-B t_*(H)^b
                    \equiv0\pmod{4096}\qquad(b\ge1).
\end{equation}

All the nonunit constant rows with 2-part below
\(4096\) are in \(E\). Indeed the first two have distinct strictly smaller
\(2\)-parts, while the last three weights after removal
of \(P,J\) have 2-part \(128\), with odd factors
\(175,-189,45\). No nonempty sum of these factors
is zero modulo \(32\). Apply \cref{G:lem:outside}.

For any simple test of degree below \(d\) we claim
\begin{equation}\label{G:eq:local}
             16\mid t_P,\quad 8\mid t_J,\quad 64\mid t_* .
\end{equation}
Let \(v\) be the 2-adic valuation with \(v(0)=+\infty\).
At the rows in \(E\), all \(t_i\) are even. In
\eqref{G:eq:pow2} with \(b=1\), the row valuations
other than \(P,J,*\) are at least eight, so
\(v(t_*)\ge\min(2+v(t_P),5+v(t_J),8)\).
Take \(b=2\). If \(v(t_P)\le3\), the smaller of
\(2+2v(t_P),5+2v(t_J)\) is below nine and occurs
just once, since the two have opposite parity.
The star valuation is strictly larger and the other
valuations are at least nine. This is impossible.
For the same reason \(v(t_J)\ge2\). Thus \(64\mid t_*\).
At \(b=3\) reduce modulo \(2^{11}\). Only the rows
of 2-part \(128\) with \(v(t_i)=1\) can contribute
at valuation ten. Their number is therefore even.
Returning to \(b=2\) modulo \(2^{10}\), their
contributions of valuation nine cancel. This forces
\(8\mid t_J\), as claimed.

The odd factors of the three
weights with 2-part \(128\) are congruent to \(3,3,1\)
modulo four. The two rows of valuation one in the
previous argument, if present, must be the first two.
Here are the details needed for this assertion.
Let \(u_i=t_i/2\) on these three rows. Modulo four
the equation with \(b=2\), divided by \(512\), reads
\begin{equation}\label{G:eq:parityform}
      2(t_P/16)^2+3u_1^2+3u_2^2+u_3^2=0 .
\end{equation}
We have used \(8\mid t_J\). The formulas hold also
for sums of tests, since \eqref{G:eq:pow2} holds on
integral combinations and the divisibilities are
preserved under addition. For \(X\) the first moment
modulo \(128\) and \(t_*(X)=320\) show that \(t_P/16\)
is odd. Its parity triple is therefore \((1,1,0)\).
Subtracting the two equations from the equation for
the sum of \(X\) and the test, then dividing by two
modulo two, shows \(u_1\equiv u_2\bmod2\).
The even count forces \(u_3\) even. In particular
\(4\mid t_{5760}\).

Now take the test \(Y\). Its five values on \(I\setminus
\{0\}\) are \((B/e_i)k_i\) by \eqref{G:eq:h}.
Using that lemma and \eqref{G:eq:local}, the \(k_i\)
in the order \(P,J,22400,-24192,5760\) are
\[
               16a,\quad 8,\quad 2c,\quad 2e,\quad4,
  \qquad 1\le a\le3,\quad 1\le c\le13,\quad1\le e\le14 .
\]
In particular \(c\equiv e\bmod2\). Write \(t_*(Y)=64h\).
The first and second moments vanish as equalities,
since \((13/2)(4725/13)^2<d\).
Substitution gives
\[
       h=12-a+4(c-e),\qquad
       8h^2=720-30a^2+27c^2-25e^2.
\]
Since \(1\le h\le11\), either \(c=e\) or \(e=c+2\).
In the latter case \((25-c)^2=379-32a+19a^2\).
The three values \(366,391,454\) lie strictly between
consecutive squares. In the former case
\(c^2=216-96a+19a^2\), with possible values \(139,100,99\).
Thus \(a=2,\ c=e=10\). The five coordinates and the
star are \(20\) times \(24,30,27,25,21,32\) respectively.
The third moment in \(t(Y)\) is consequently
\(-20^3\cdot1572480=-650d\).
But on expanding the cube only the third moment in
\(\lambda(Y)\) survives. Its absolute value after
division by \(13^3\) is at most \(12(4725/13)^3<31d\).
This contradiction completes the proof of \cref{G:goal}.

\clearpage
\part{The large Ree groups and the Tits group}
\section{Three cyclic tori}

\begin{theorem}\label{Re:goal}
For \(q=2^{2e+1}\) with \(e\ge1\), the group
\({}^2F_4(q)\) has tensor recognition.
\end{theorem}
Write \(G={}^2F_4(q)\) and \(q=2t^2\), where \(t=2^e\).
We will return to the simple derived subgroup at \(q=2\)
in \cref{Ti:sec:13}. Put
\begin{align*}
 Q&=q^{12},& U_\pm&=q+1\pm 2t,& Z&=q^2-q+1,\\
 R_\pm&=q^2+q+1\pm2t(q+1),&
 P&=R_+R_-=q^4-q^2+1,\\
 M&=(q^4-1)^2 ZP,& B&=M/R_+,& |G|&=QM .
\end{align*}
Here \(U_+U_-=q^2+1\). We use the order formula, the
classification of rational maximal tori by twisted conjugacy
and ordinary Deligne--Lusztig theory as in \cite{Carter,DM,MTgroups}.
We give the details of the torus arguments, including the
normalizer indices, since the difference between twelve and six
will be important.

\begin{lemma}\label{Re:lem:tori}
There are cyclic maximal tori of orders \(R_+,R_-,Z\).
For \(R_\pm\) every nonidentity element has centralizer
the torus, and the normalizer acts with order twelve.
For \(Z\) the same centralizer assertion holds for the
nonidentity elements in the subgroup of order \(Z/3\), and the
normalizer acts with order six, by the powers of \(q\).
In these three cases the indicated subgroups of orders
\(R_+,R_-,Z/3\) are Hall subgroups.
\end{lemma}
\begin{proof}
The primes in \(P\) have order twelve on \(q\), by
\((q^2+1)P=q^6+1\) and \((P,q^2+1)=1\).
None divides both \(R_\pm\) as it would divide \(q+1\).
The primes in \(Z/3\) have order six on \(q\), since
\(q\equiv-1\bmod3\) gives \(Z_3=3\).
Neither seven nor thirteen can occur here, since two
has order three and twelve, respectively, at those primes
and \(q\) is an odd power of two. Thus these primes
are at least nineteen. The Hall assertions follow.

Write the Steinberg endomorphism on the cocharacter
lattice of a rational torus as \(tD\), where
\(D^2=2w\), \(w\) in the absolute Weyl group \(W\).
The operator \(D\) is integral and scales lengths by
\(\sqrt2\). The possible operators are in one coset
of \(W\), with rational tori parametrized by conjugation
under \(W\). Their orders are \(|\det(1-tD)|\).
Take a rational torus containing an element of prime
order \(\ell\) in \(P\). Then \(w\) has eigenvalue
\(q^{-1}\) modulo \(\ell\). Its characteristic polynomial
must be \(\Phi_{12}\) by degree and \(\ell\nmid |W|\).
The polynomial of \(D\) has the form
\(X^4-aX^3+bX^2-2aX+4\) since its eigenvalues are
nonreal and of modulus \(\sqrt2\). Comparison of
its product with its value at \(-X\) gives
\(a^2=2b,\ b^2-8b+12=0\), so \(b=2,\ a=\pm2\).
Changing \(D\) to \(-D\) gives both orders.

Similarly start with a prime in \(Z/3\).
The operator \(D\) has a root of \(X^4-2X^2+4\)
as eigenvalue, since \(w\) has a primitive sixth root
as eigenvalue. This polynomial is irreducible over
\(\QQ\). In fact the field of a root is
\(\QQ(\sqrt{6},\sqrt{-2})\). Thus the torus has order
\(Z\). In both constructions the operator is irreducible
over \(\QQ\), and has simple reduction of its spectrum
at the primes in question. For the first construction
use irreducibility and separability of the polynomial
of \(w\) and for the second use the displayed quartic.
The kernel on the \(\ell\)-torsion has dimension one,
so the tori are cyclic, using \(Z_3=3\) also.

Apply \cref{lem:regular} with \(A=D\), which is
invertible at these odd primes. The centralizer is
the torus, and taking prime-order powers gives the
remaining centralizer assertions.

By Lang's theorem the rational Weyl group is \(C_W(D)\).
In the first construction it lies in the roots of unity
of \(\QQ[w]=\QQ(\zeta_{12})\) and contains \(w\), hence
has order twelve. In the second the roots of unity of
\(\QQ[D]\) have order dividing six, and again \(w\)
attains the bound. It acts by \(q^{-1}\) on the rational
torus. This also proves the corresponding statements
for the normalizers of the indicated Sylow subgroups,
since their centralizers determine the tori.
\end{proof}

\section{A small power of two}

Assume the center simple and apply \cref{sec:local}
with \(R=R_+\), \(T\) the corresponding torus, and \(r=12\).
There are at least two columns since \(R>13\).
Use all primes of \(R\), including thirteen when it occurs.
Thus \eqref{eq:ci} holds at all constant positions
and \(\sum_{i\in I}c_i^2\le12\).

\begin{lemma}\label{Re:lem:small}
If \(i\ne0\) is a constant row with \(u=(d_i)_2\le2t\),
then \(\chi_i\) has only nontrivial unipotent constituents.
In particular all nonunit constant degrees are even.
\end{lemma}
\begin{proof}
Use \cite[Theorems 7.1 and 7.2]{U} with the twenty-four long
roots of the dual \(F_4\). They are the vectors
\(\pm e_a\pm e_b,\ a<b\), with independent signs.
They span the lattice up to a power of two, so detect
every nontrivial semisimple parameter. The congruences
in \eqref{eq:ci} and \(R>48u\) suffice for \(t\ge4\)
and also for \(t=2,\ u\le2\).

Suppose \(t=2,\ u=4\), so \(R=109>24u\).
By the more precise assertion of \cite[Theorem 7.2]{U}
the least common multiple \(l\) of all orders on these
weights is at most \(109/(109-96)<9\). It is odd.
If greater than one it is \(3,5\) or \(7\).
The weighted mean number of nonidentity values among
the twenty-four roots is then
\[
                    \frac{109(l-1)}{4l}.
\]
Here each constituent is weighted by its share of the degree.

For three, write the parameter in four coordinates
modulo three and let \(a\) count its nonzero coordinates.
There are \(4\binom{4-a}2+2\binom a2\ge6\) vanishing
roots, i.e. roots taking value one. Thus at most eighteen
nonidentity values occur. For five two coordinates must
agree up to sign, since there are only three choices
up to sign. The nonidentity count is a multiple of four
since the square of the dual Frobenius preserves the
geometric class and raises the values to the eighth
power, of order four. Thus the count is at most twenty.
For seven, to have no vanishing long root the absolute
residue classes must be \(0,1,2,3\), giving a vanishing
short root. The dual Steinberg endomorphism interchanges
the two root lengths up to powers of two, so the numbers
of vanishing roots of both lengths coincide. The count
is thus at most twenty-two. Each upper bound is smaller
than the required mean.

All parameters are therefore trivial. The unit cannot
occur since \(i\) is noncanonical. The generic degrees
given below show that every remaining unipotent degree
is even. Applying this conclusion at \(u=1\) proves
the last assertion.
\end{proof}

The rational ranks of \(G,T\) are two and zero.
By \cref{Re:lem:small}, \eqref{eq:DL} and \eqref{eq:lift}
apply with \(r=12\), in particular
\[
             \sum_{i\in I}c_i^2=12,\qquad
             \sum_{i\in I}c_i d_i=B.
\]

Since \(B\equiv1-2t\bmod q\), there exists a nonunit
constant row with
\begin{equation}\label{Re:eq:choice}
           (|c_i|)_2(d_i)_2\le2t.
\end{equation}
Fix such a row, and abbreviate \(c=c_i,\ h=d_i\).
Thus \(1\le |c|\le3\). By \cref{Re:lem:small} and the
degrees below, \(u=vt\), where \(v=1,2\) and
\(v=1\) if \(|c|=2\). Put
\begin{equation}\label{Re:eq:s}
      s=\frac{uB}{h},\qquad
      \delta=\frac{12v}{c},\qquad s=kR+\delta t .
\end{equation}
These are integers. Indeed \(h\mid QM\) and \((h,R)=1\)
give \(h/u\mid B\). Also \(B\equiv12\bmod R\), from
the formula for \(B\) and \(q^{12}\equiv1\bmod R\),
or from the twelve fixed points of \(T\) on a regular
class in \(T\). Thus \eqref{eq:ci} gives the residue.
Since \(s\) is odd, \(k\) is odd, necessarily positive
as \(R>24t\).

\begin{lemma}\label{Re:lem:excludeA}
The chosen degree \(h\) cannot be \(A=t(q^2-1)(q^3+1)\).
Nor can it be \(3A\) when \(c=3\).
\end{lemma}
\begin{proof}
We use \cref{lem:moment} for two different moduli.
For \(R\) we have \(b=0\) in \eqref{eq:shape} by
\eqref{eq:lift}. For the torus of order \(Z\) use the
modulus \(R_0=Z/3\) with \(r=6\). At \(q\ge32\)
there are more than seven columns. Indeed a single
prime gives \((R_0-1)/6\), and two primes give at
least \(3+5\) since they are at least nineteen and
one modulo six. Hence \(b=0\) by \eqref{eq:shape}
and the unit term. At \(q=8\) all three charges at
\(R_0=19\) have prime order. Thus for either modulus
we can apply \eqref{eq:gap}, using \(a_\nu\le 2r\).

For \(c=3\) at \(R\) there are at most four constant
positions. Since \(A<tq^5,\ R>q^2,\ B>q^{12}/3\)
for \(q\ge32\) and \(B>q^{12}/4\) also at \(q=8\),
we have \(24(3A/R)^4<QB\). This excludes \(3A\).

For \(A\) use \(Z\). For \(q\ge32\) we have
\(A<q^6/8\) (with \(A<q^6/(2t)\) in general),
\(R_0>q^2/3.1\) and \(d=QM/Z>0.95q^{24}\).
Thus \(12(A/R_0)^6<d\).
At eight the same estimate with exponent five
forces \(j=6\). Use the multiplicity refinement
\cite[Theorems 14.1 and 15.1]{U} with prime nineteen,
index six and cyclic complement of order three.
Here \(E\) is the spectral support of \(V\), since every
nonidentity element of the Sylow subgroup is detected
by this charge. The powers below six miss \(E\), and
a nonzero sixth moment gives a constituent in \(E\).
The number \(N_6\) in the cited bound is one. Indeed the
normalizer inverts the complement, since \(8\equiv-1\bmod3\).
In the metric group of order nine acted on by the normalizer,
this inverts both the canonical subgroup of order three
and its dual quotient. Thus no nonzero point is fixed by
the whole group of order six. Consequently
\[
             A^6\ge3\cdot19^5 d\cdot 9 .
\]
But \(A/19=3402\), and
\(19\cdot3402^6<27\cdot 8^{12}(8^4-1)^2(8^4-8^2+1)\).
This proves the lemma.
\end{proof}
\section{The unipotent degree calculation}\label{Re:sec:deg}

We use the generic unipotent degrees for the Ree groups
\cite[Chapter 13]{Carter}, with the corrections in
\cite[Appendix F, p.~77]{Craven}. The variable in
that appendix is \(\sqrt q\) here. Its factors
\(\Phi'_8,\Phi''_8,\Phi_{12},\Phi'_{24},\Phi''_{24}\)
are \(U_+,U_-,Z,R_+,R_-\), respectively.
Only the degree polynomials
are needed. In our notation, besides \(1\), \(q^{12}\),
\(q^5 ZP\) and two characters of degree \(q^6 A\),
they are given below. The multiplicity letters on the
right refer to \(\chi_i\), adding multiplicities for
the same generic degree.
\begin{equation}\label{Re:eq:deg}
\begin{array}{c|l|c}
 &\text{degree}&\text{multiplicity}\\ \hline
 A&t(q^2-1)(q^3+1)&m\\
 A_0&q ZP&b\\ \hline
 J_\pm&q^2(q-1)^2U_\mp^2 Z R_\mp /12& j_\pm\\
 K_\pm&q^2(q+1)^2U_\pm^2 Z R_\mp /4& a_\pm\\
 D_\pm&q^2(q^2-1)^2 Z R_\mp /4& d_\pm\\
 I&q^2(q^2-1)^2 P/6&i_0\\
 H&q^2(q^4-1)^2 /3&h_0\\
 L&q^2(q^2+1)^2 P/2&l\\
 J_0&q^2(q-1)^2 ZP/3&f
\end{array}
\end{equation}
The four degrees larger than this display are excluded
by \(h\le2t B/(R-24t)\). Indeed \(B<q^{12}\) and
\(R-24t>0.9q^2\), so this bound is less than
\(0.6 q^{11}\), whereas those degrees exceed \(0.8q^{11}\).
The unit has already been excluded.
We call the terms below the horizontal line following
\(A_0\) the large terms. They have 2-part at least
\(q^2/4>2t\), so \(m\ge1\). Since
\(A/t\equiv-1\bmod 2t\) and all the other degrees
are divisible by \(q\), \eqref{Re:eq:s} gives
\begin{equation}\label{Re:eq:m}
                km+v\equiv0\bmod 2t .
\end{equation}

\begin{lemma}\label{Re:lem:second}
Writing \(c'\) for the common value of \(\chi_i\)
on nonidentity elements of the torus of order \(R_-\),
one has
\begin{align}
 c &=m+j_+-a_++d_++h_0,\nonumber\\
 c'&=-m+j_--a_-+d_-+h_0,\qquad |c'|\le3 .
 \label{Re:eq:cc}
\end{align}
In particular \(R_-\mid s\) if \(c'\ne0\).
\end{lemma}
\begin{proof}
On either torus each unipotent irreducible takes a
constant value off the identity. This is its coefficient
in \(R_T^G(1)\), by the regular semisimple character
formula, and has absolute value at most \(\sqrt{12}\)
by orthogonality. Its value is the residue of its degree
modulo the torus order, by restriction. These residues
for the plus torus are \(1\) at \(A,J_+,D_+,H\),
\(-1\) at \(K_+\), and zero elsewhere in \eqref{Re:eq:deg}.
For the minus torus interchange the signs in the subscripts
and reverse the value at \(A\). They follow by reducing
\(q^2+q+1\) to \(\mp2t(q+1)\) and \(q^6\) to \(-1\),
using \(q=2t^2\). The plus formula follows from
\cite[Proposition 4.1]{U} at our constant row.

For the bound at the other torus we justify the use of
the column pairing also outside its support. More generally,
suppose that all nonidentity elements in a cyclic torus
of order \(R'\) have that same torus as centralizer,
and take all its primes as in \cite[Proposition 4.1]{U}.
For a simple \(J\) of degree \(<d'=|G|/R'\) we claim
\[
        \langle\chi_J,\Ind_T^G(1-\xi_\ell^a)\rangle
                                =V^\ell_a(J)
\]
without assuming that \(J\) is a column row. In fact
in the proof of \Aref{Lemma 12.2}, write
\(T=P_\ell\times L\). The sum of the canonical vectors
of \(xz\), \(z\in L\), at fixed \(1\ne x\in P_\ell\)
is fixed by the complementary Weyl action. For \(z\ne1\)
choose a prime \(\nu\mid |z|\). The vector at \(xz\)
lies in the complementary block at the \(\nu\)-part of
\(z\). This block is preserved by \(S_\ell\) and has
only degrees \(d'\), by the cyclic centralizer theorem,
as in \cite[Theorem 5.1]{U}. Consequently
\[
   |L|^{-1}\sum_{z\in L}\chi_J(xz)
                         = |P_\ell|(S_\ell)_{X_x,J}.
\]
In extracting this entry from the orbit array, \(J\)
misses every signed coordinate, since they have degree
\(d'\). Thus the Fourier inversion of \Aref{Lemma 12.2}
applies unchanged, proving the claim.

For \(R'=R_-\), all these pairings are \(c'\), by
the constant value on the torus. The chosen degree
is smaller than \(d'\). Hence either \(c'=0\) or
this is a constant row at the second torus as well,
and \((c')^2\le12\). Since \(h\equiv c'\bmod R_-\),
the last assertion follows from \(sh=uB\).
\end{proof}
\section{The two lowest degrees do not suffice}
\begin{proposition}\label{Re:prop:large}
The character \(\chi_i\) contains a large term.
\end{proposition}
\begin{proof}
Otherwise \(h=mA+bA_0,\ c=m,\ c'=-m\).
By \eqref{Re:eq:choice} the integer \(m\) is odd, hence
\(m=1\) or \(3\) and \(v=1\). If \(b=0\) this contradicts
\cref{Re:lem:excludeA}. Suppose \(b\ge1\). Put \(y=s/R_-\),
an odd integer by \cref{Re:lem:second}. Then
\[
            y=\frac{t(q^4-1)^2 Z}{h},\qquad
            y(q+1)\equiv-3/m\bmod P .
\]
Indeed modulo \(P\) we have
\(m y(q-1)(q+1)^2\equiv(q^4-1)^2\), after canceling
\(tZ\). Cancel \((q-1)(q+1)\) and use
\((q^2-1)(q^2+1)^2\equiv-3\bmod P\).
The positive integer
\[
            n=\frac{y(q+1)+3/m}{P}
         \ \le\ \frac{t(q^4-1)^2(q+1)}{qP^2}+\frac3P
         \ <\ 2t
\]
is \(3/m\) modulo \(q+1\). Thus \(n=3/m\), which gives
\(y=(3/m)q^2(q-1)\), an even number.
\end{proof}

\subsection{Size and a second congruence}
For a degree \(X\) write
\[
               w(X)=12RX/B,\qquad
        W=w(h)=12vt/(k+\delta t/R).
\]
We will use the following elementary bounds. Write
\(a=a_++a_-\), \(j=j_++j_-\) and \(d_0=d_++d_-\).
Then
\begin{equation}\label{Re:eq:weight}
  W\ \ge\ \alpha j_++ j_-+3a+3d_0+2i_0+4h_0+6l+4f,\qquad
  \alpha=\frac{q^2 R}{(q+1)^2 U_+^2}>\tfrac12 .
\end{equation}
For instance \(w(J_+)=\alpha\),
\(w(J_-)=q^2 R^2/((q+1)^2 U_-^2 R_-)\),
\(w(K_+)=3q^2 R/((q-1)^2 U_-^2)\),
\(w(K_-)=3q^2 R^2/((q-1)^2 U_+^2 R_-)\).
For \(D_\pm\) the weights are \(3q^2R/(q^2+1)^2\)
times \(1,R/R_-\), respectively. For \(I,H,L,J_0\)
they are
\[
 \frac{2q^2R^2}{(q^2+1)^2 Z},\quad
 \frac{4q^2R}{Z R_-},\quad
 \frac{6q^2R^2}{(q^2-1)^2 Z},\quad
 \frac{4q^2 R^2}{(q+1)^2(q^2+1)^2}.
\]
The inequalities follow immediately using \(q=2t^2\).
For \(\alpha\) one may use \(R=(q+1)U_+-q\),
and directly \(\alpha=6976/13689\) at \(t=2\).
In particular \(\alpha>0.7\) at \(t\ge4\)
and \(\alpha>0.85\) at \(t\ge8\).

\begin{lemma}\label{Re:lem:cminus}
For \(t\ge4\) one has \(c'=0\).
\end{lemma}
\begin{proof}
By \cref{Re:prop:large} and \eqref{Re:eq:weight} we have
\(k<35t\). If \(c'\ne0\), \cref{Re:lem:second} gives
\[
               2k(q+1)+\delta/2=nR_-
\]
with \(n\) a positive integer, by subtracting \(kR_-\)
from \(s\). As \(R_-\ge0.75 q^2\), the inequality
\(0<n<q+1-12\) follows for \(t\ge4\).
But \(n\equiv\delta/2\bmod(q+1)\).
This forces \(n=\delta/2\) and
\(2k=(\delta/2)(q-2t)\), contradicting oddness of \(k\).
\end{proof}

Put \(Z'=Z/3\). The denominators in \eqref{Re:eq:deg} are
units modulo \(Z'\). Since \(q^2\equiv q-1\) and
\(q^3\equiv-1\), the degrees \(I,H,L\) have residues
\(1,-1,-1\), respectively. All other displayed degrees
contain a factor \(Z\) in the numerator. Hence
\begin{equation}\label{Re:eq:z}
         h\equiv z:=i_0-h_0-l\bmod Z',\qquad Z'\mid sz .
\end{equation}

\begin{lemma}\label{Re:lem:z}
For \(t\ge4\) one has \(z=0\) and \(s\mid3(q^4-1)^2\).
Also \(m\ge v,\ W\ge m,\ k<12t+1\).
\end{lemma}
\begin{proof}
By \cref{Re:lem:cminus},
\[
         m+a_-=j_-+d_-+h_0 .
\]
This gives \(W\ge m\) by \eqref{Re:eq:weight}, while
the parity of \(m\) is the parity of \(v\).
This proves the final bounds, since \(|\delta|t<R\).
Since \(R-Z=2tU_+\), \eqref{Re:eq:z} gives
\[
              Z'\mid z(kU_++\delta/2),\qquad |z|\le W/2 .
\]
For \(t\ge8\) we have \(kW\le24t/(1-24t/R)<24.3t\).
For \(t\ge32\) the absolute value of this product is
at most \(12.15t(q+13+2t)<Z'\). The second factor is
positive, so \(z=0\).

For \(t=4,8,16\), respectively, \(Z'=331,5419,87211\)
is prime. Indeed at any prime divisor the order of two
must be \(30,42,54\), respectively, since \(q=2^5,2^7,2^9\)
has order six and two has order six at no prime.
Below the respective square roots this leaves no candidate
in the first case, only \(43\) in the second, and
\(109,163,271\) in the third. The remainders are
\(1\) in the second case and \(11,6,-51\) in the third.
Thus \(|z|\le12t/(1-24t/R)<Z'\) implies that if \(z\ne0\)
then \(kU_++\delta/2=nZ'\) for a positive integer \(n\).
As \(k\le12t\) and \(|\delta/2|\le12\), we have
\[
\begin{array}{c|c|c|c}
 t&U_+&Z'&n\ \text{at most}\\ \hline
 4 &41&8\cdot41+3&5\\
 8 &145&37\cdot145+54&2\\
16 &545&160\cdot545+11&1
\end{array}
\]
In the first and third lines \(nZ'\) is within fifteen
of an even multiple of \(U_+\), hence more than twelve
from every odd multiple. In the second line the distances
to the nearest multiples are \(54,37\). This contradicts
the oddness of \(k\) and the bound on \(|\delta/2|\).

Finally \(Z'R_-\mid h\) by \eqref{Re:eq:z} and
\cref{Re:lem:cminus}, since these factors are coprime.
Cancel them in \(sh=uB\) and use oddness of \(s\).
\end{proof}
\section{Regular values on tori of square order}\label{Re:sec:regular}

We now assume \(t\ge4\). Write
\[
          Y_1=q-1,\quad Y_2=q+1,\quad
                  Y_+=U_+,\quad Y_-=U_- .
\]
We include details of a method for extracting regular
values from degrees. In particular a character value
table for \(G\) is unnecessary.

\begin{lemma}\label{Re:lem:orders}
There is a single rational conjugacy class of maximal
tori for each of the four orders \(Y_x^2\).
The rational Weyl group orders \(w_x\) are \(16,48,96,96\)
respectively. At least \(Y_x^2-12Y_x\) elements of such
a torus are regular.
\end{lemma}
\begin{proof}
Continue the notation \(tD,\ D^2=2w\) of \cref{Re:lem:tori}.
In the order just listed consider the four quadratic
polynomials
\[
               X^2-2,\quad X^2+2,\quad
                         X^2+2X+2,\quad X^2-2X+2 .
\]
If the polynomial of \(D\) contains the indicated factor
with multiplicity two, the order is \(Y_x^2\), and
the Deligne--Lusztig sign is positive. Indeed the
eigenvalue \(\sqrt2\) has multiplicity two or zero.

We show that the sum of the reciprocals of the
rational Weyl group orders for each such case is
respectively \(1/16,1/48,1/96,1/96\).
For any prime \(\ell\ge5\) dividing \(Y_x\), its part in a
torus order is the \(\ell\)-part of \(Y_x\) raised to
the multiplicity of the specified quadratic.
In fact \(\ell\nmid |W|\), and a contributing eigenvalue
of \(w\) must have the order of \(q\) modulo \(\ell\),
respectively \(1,2,4,4\). On the corresponding rational
spaces \(D^2=2,\ D^2=-2\) or \(D^4=-4\).
The last polynomial \(X^4+4\) factors as the product
of the last two quadratics. All the quadratics here
are irreducible over \(\QQ\), and the factors \(Y_x\)
are pairwise coprime. This proves the assertion.

Use the regular character formula for the trivial
character in the form
\[
             1=\sum_T \frac{\epsilon_G\epsilon_T}{w_T}
                                                    \frac M{|T|}.
\]
Here and below the sum is over rational conjugacy
classes of tori, with \(w_T\) the rational Weyl group
order. Reduce modulo the prime-to-three part \(Y_x'\)
of \(Y_x\). Only the double occurrence can contribute.
In the four cases \(M/Y_x^2\) reduces respectively to
\(16,48,96,96\). For the last two use \(q^2=-1\),
\(U_\mp^2=8q,\ Z=-q,\ P=3\) modulo \(U_\pm\).
These congruences hold for every \(t\), with the same
coset of operators \(D\), so the reciprocal sums have
the stated values. Indeed the denominators divide
\(|W|\), and \(Y_x'\) tends to infinity. In the case
\(q+1\) use \((q+1)_3=3(2e+1)_3\) by lifting the exponent.

For \(D^2=2\) the orthogonal map \(D/\sqrt2\) is an
involution with fixed space in no root hyperplane.
Otherwise it would negate a root, impossible since
it exchanges the two sets of root directions.
It therefore stabilizes a chamber, giving the unique
diagram class. For \(D^2=-2\), take a short root \(r\).
The long root \(Dr\) is perpendicular to \(r\).
There are twenty-four possible images of \(r\) under
\(C_W(D)\). The stabilizer fixes both vectors and is
in the Weyl group on their common perpendicular,
of type \(A_1\times A_1\) with unequal root lengths.
This follows by taking \(r=e_1,\ Dr=e_2+e_3\)
in the usual coordinates, using the pointwise
stabilizer theorem for Weyl groups. The operator \(D\)
interchanges the two directions there, so the stabilizer
has order at most two. For the last two quadratics
the inner product \((r,Dr)\) is \(\pm1\), and the
perpendicular root system is \(B_2\), using \(r=e_1\),
\(Dr=\pm e_1+e_2\). Its subgroup commuting with \(D\)
consists of rotations, of order at most four.
The bounds \(48,96,96\) and the reciprocal sums prove
uniqueness. A torus of order \(Y_x^2\) must belong to
the specified case by considering any prime in \(Y_x'\).

Finally use the character lattice, on which the
corresponding scaled operator has the same quadratic
equation \(D^2-aD+b=0\). Each root \(\gamma\)
has order \(Y_x\) on the finite torus. Indeed
\[
        (1-tD)^{-1}\gamma
         =\frac{(1-at)\gamma+tD\gamma}{1-at+bt^2}
\]
has exact denominator \(Y_x\). The two vectors in
the numerator are independent modulo every odd prime
dividing \(Y_x\), since their Gram determinant is a
power of two. For a short root the squared lengths
are \(1,2\) with inner product \(0,\pm1\), and for a
long root they are \(2,4\) with inner product \(0,\pm2\).
This also applies to the first quadratic since \(D\)
interchanges the two root directions up to scaling.
The kernel of each root has size \(Y_x\). Opposite
roots have the same kernel, and the endomorphism pairs
short and long directions with equal kernels. Thus
there are at most twelve kernels to exclude.
\end{proof}

\begin{lemma}\label{Re:lem:values}
Let \(b_x\) be the value of \(\chi_i\) at regular
elements of the torus of order \(Y_x^2\). Then
\begin{align}
 b_1&=b+2a+2l,&
 b_2&=-3b-2j+4f+2l,\label{Re:eq:b12}\\
 b_\pm&=3b\pm2m-4j_\pm-4a_\mp-3d_\pm+d_\mp-2i_0+2f .
             \label{Re:eq:bpm}
\end{align}
Moreover
\begin{equation}\label{Re:eq:norm}
         Y_x^2\mid s b_x,\qquad
    \sum_x \frac{(1-12/Y_x)b_x^2}{w_x Y_x^2}\le1 .
\end{equation}
\end{lemma}
\begin{proof}
The value at such an element of a unipotent irreducible
\(\rho\) is \(b_{x,\rho}=\langle\rho,R_{T_x}^G(1)\rangle\)
by the regular semisimple formula. Indeed only the trivial
torus character pairs with the unipotent series, and
the character formula evaluated at the regular element
gives the asserted value by Fourier inversion on the torus.
Deligne--Lusztig orthogonality gives
\(|b_{x,\rho}|\le\sqrt{w_x}\).
The regular character formula for \(\rho\) gives
\[
       \rho(1)=\sum_T \frac{\epsilon_G\epsilon_T}{w_T}
                 \frac M{|T|}\langle\rho,R_T^G(1)\rangle .
\]
Reduction as in \cref{Re:lem:orders} gives
\(\rho(1)\equiv b_{x,\rho}\bmod Y_x'\).
Here \(Y_1'\ge31,\ U_\pm'\ge25\) and \(Y_2'\ge11\).
For the latter, use the valuations in that proof
for \(q=32,128\), and \( (q+1)/(3(2e+1))>11\)
thereafter. Thus a residue of absolute value at most
four determines \(b_{x,\rho}\) uniquely, since
\(4+\sqrt{48}<11\).

Reduce \eqref{Re:eq:deg} accordingly. At \(q=1\) in the
residue ring, \(U_\pm^2 R_\mp=2\), giving two on each
\(K_\pm\) and on \(L\), and one on \(A_0\).
At \(q=-1\) the nonzero terms are \(-3\) on \(A_0\),
\(-2\) on each \(J_\pm\), four on \(J_0\) and two on \(L\).
Modulo \(U_\pm\) use \(q^2=-1,\ 2t=\mp(q+1)\),
\(R_\pm=-q,\ R_\mp=3q\), giving \eqref{Re:eq:bpm}.
This proves the values.

By \eqref{eq:class} at a regular element,
\(QM b_x/(h Y_x^2)\) is integral. Since
\(QM/h=(Q/u) R s\), this gives the divisibility.
The regular elements on each torus fuse by its normalizer
and the four sets of classes are disjoint.
Use the formula for \(S\) in \eqref{eq:class} and unitarity
of the normalized modular matrix on the column \(i\),
with the lower bounds in \cref{Re:lem:orders}.
\end{proof}

\section{The larger fields}

Assume \(t\ge32\).

First suppose \(b_1=0\). Thus \(b=a=l=0\).
By \eqref{Re:eq:cc} we have \(1\le m\le c\le3\).
Every term occurring in \(\chi_i\) except \(A\) is
divisible by \((q-1)^2\), while
\((mA/(q-1),q-1)=1\). Thus \(q-1\mid s\).
More generally for \(p_0\mid(q-1)\) dividing \(s\)
we have
\begin{equation}\label{Re:eq:k}
    k\equiv-\delta(3t-2)\bmod p_0 ,
\end{equation}
since \(R\equiv3+4t\) and \((3+4t)(3-4t)\equiv1\).
So \(k+\delta(3t-2)\) is a positive odd multiple
of \(q-1\). This is impossible at \(t\ge64\) as
\(k<12t+1,\ \delta\le24\).
At \(t=32\) the only possible multiple is \(2047\),
requiring \(17<\delta<22\), also impossible.

Suppose \(b_1>0\). By \eqref{Re:eq:norm} we can subtract
\(kY_1^2\) from \(s\) and divide by \(2t\) to get
\[
          Y_1^2\mid b_1(k(q+1+3t)+\delta/2).
\]
The factor in parentheses is positive, whence
\[
       k b_1\ge\frac{(q-1)^2}{q+13+3t}
                    >0.94 q>2kW .
\]
Here \(kW<24.3t\) as in \cref{Re:lem:z}.
We show that all four values in \eqref{Re:eq:norm}
must be nonzero. In fact by \cref{Re:lem:cminus,Re:lem:z},
\[
 \begin{split}
 b_2&=-3b_1+6a+8l+4f-2j,\\
 b_+&=3b_1-10a-8l+2f+6m-4c+d_0+2h_0,\\
 b_-&=3b_1-10a-8l+2f-6m+d_0+2h_0 .
 \end{split}
\]
In the first line the positive terms are at most \(2W\)
by \eqref{Re:eq:weight} with \(i_0=h_0+l\).
In the last line use \(m\le j_-+d_-+h_0\) to get
\(10a+8l+6m\le6W\). In the middle line use
\(c\le m+j_++d_++h_0\) and \(\alpha>0.85\) to get
\(10a+8l+4c-6m\le5W\).
Thus \(b_2<0,\ b_\pm>0\).

Since the four \(Y_x\) are relatively prime,
\eqref{Re:eq:norm} and arithmetic-geometric means give
\[
  (q^4-1)^2\le s\prod_x |b_x|
      \le \frac{s(q^4-1)\sqrt{16\cdot48\cdot96^2}}
                     {16(1-12/U_-)^2}
                  < 170s(q^4-1).
\]
This is impossible since
\(s\le(12t+1)R+24t<(q^4-1)/170\)
for \(t\ge32\).
\section{Three intermediate fields}

We have \(t=4,8,16\), with largest prime divisor
\(p_0=31,127,73\), respectively, of \(q-1\).
In each case \(p_0\mid s\). Indeed, if \(b_1=0\)
use the same argument as at the beginning of the
preceding section. Otherwise \eqref{Re:eq:norm} gives
\[
            0<b_1\le \frac{4(q-1)}{\sqrt{1-12/(q-1)}}
                       < p_0^2,\qquad p_0^2\mid s b_1.
\]
So \eqref{Re:eq:k} holds in all cases. We detail the short
residue argument to keep the small fields explicit.

We have \(k\le12t\) and \(m\le W\).
For \(\delta<0\) there is the further bound
\[
       W\ge m+3a_+\ge4m+3|c|,\qquad
       k\le\frac{12vt}{4v+3}+\frac{24t}{R}
\]
from \eqref{Re:eq:cc} and \eqref{Re:eq:weight}, using
\(m+a_-=j_-+d_-+h_0\). Thus \(k\le8,17,34\)
respectively in this case. Since \(k\) is odd, its
residue is \(p_0-\delta(3t-2)\) modulo \(2p_0\).
The positive residues within these bounds are as follows,
with the two entries at negative \(\delta\) in the last
line written as pairs.
\[
\begin{array}{c|ccccc|c}
 &\delta=4&6&8&12&24& (\delta,k),\ \delta<0\\ \hline
 t=4&-&33&13&35&39&-\\
 8&39&-&-&-&-&(-6,5)\\
 16&35,181&89&143&105&137&(-8,3),\ (-24,9)
\end{array}
\]
For clarity, the first row comes from the odd multiples
of \(31\) in the interval
\((10\delta,10\delta+48]\) for positive \(\delta\),
and the other two from the same condition with
\(22,127\) and \(46,73\) in place of \(10,31\).

\stage{Positive \(\delta\)}
Use \(km+v\equiv0\bmod2t,\ m\le W<12vt/k\).
Here \(v=2\) precisely in the columns marked \(8,24\).
For \(t=4\) the least positive \(m\) from the congruence
in the four occupied columns is \(7,6,5,2\).
The first and third exceed \(W\). At the second
and fourth we have \(m>c\), so \(W\ge m+3(m-c)\),
again impossible. For \(t=8\) we would have \(m\ge9\).
For \(t=16\) the successive least values, in the
displayed order including both entries in the first
column, are \(21,3,23,2,7,14\). Only \(m=2\)
at \(k=143,\ c=3\) can satisfy the bound.
But \(m+a_-=j_-+d_-+h_0\) and
\(j_++d_++h_0=1+a_+\) imply \(W\ge2+\alpha\),
whereas \(384/143<2.85\).

\stage{Negative \(\delta\)}
At \(t=8,\ k=5,\ c=-2\) the least \(m\) is three.
Thus \(a_+\ge5\), and \(w(K_+)>4\) gives
\(W>23\), whereas \(W<20\).
At \(t=16,\ k=9\) we need \(m\ge14\), giving
\(W\ge59\) whereas \(W<43\).
Finally \(t=16,\ k=3,\ \delta=-8\) gives
\(s=73\cdot11467\), and \(11467\) is coprime to
\[
      (512-1)(512+1) U_+U_-
      =(7\cdot73)(27\cdot19)(5\cdot109)(13\cdot37).
\]
This contradicts \cref{Re:lem:z}.
\section{The field of eight elements}

Here \(R=109,\ R_-=37,\ Z=57\).
We have \(k<95\) by \eqref{Re:eq:weight} and the
exact value of \(\alpha\).
If \(c'=0\), then \(m+a_-=j_-+d_-+h_0\).
Each of \(J_-,D_-,H\) has weight greater than ten.
Thus \(W>10m\) and
\(k<24v/(10m)+48/109<3\) since \(m\ge v\).
At \(k=1\) the integer \(s=109+2\delta\) is one of
\[
            101,117,\quad 97,121,\quad 93,125,\quad
                              85,133,\quad 61,157 .
\]
None divides
\(B=3^5\cdot5^2\cdot7^2\cdot13^2\cdot19\cdot37\),
except possibly \(117=9\cdot13\) and \(133=7\cdot19\).
For both exceptions \(v=1\) and \(\delta>0\).
Thus \(m\ge3\) by \eqref{Re:eq:m}, impossible since \(W<24\).

If \(c'\ne0\), then \(37\mid s\), or
\(k\equiv\delta\bmod37\). As \(\delta\) is even
and \(k\) odd this gives \(k\ge13\). Now \(W<4\),
so among the large terms only \(J_+\) can occur,
by the weights computed in the proof of \eqref{Re:eq:weight}. Thus \(c=m+j_+>0\)
with \(j_+\ge1\), and \(k=37+\delta\).
If \(c=2\), then \(v=1,\ k=43\) and \(s=37\cdot127\),
which does not divide \(B\). If \(c=3\) and \(m=1\),
then \(v=1\) and \(W<1\), excluding two \(J_+\).
The last possibility \(c=3,\ m=2,\ v=2,\ k=45\)
gives \(s=37\cdot7\cdot19\). But \(h=2A+bA_0+J_+\)
is divisible by nineteen, whereas \(uB/s\) is not.

This excludes the last field. We have contradicted the
existence of the row required by \eqref{Re:eq:choice} in
every case, proving \cref{Re:goal}.
\section{The Tits group and the two classes at thirteen}\label{Ti:sec:13}
\begin{theorem}\label{Ti:goal}
The Tits group \(G={}^2F_4(2)'\) has tensor recognition.
\end{theorem}
Write \(\widetilde G={}^2F_4(2)\). We use the order and
simplicity theorems and the description of rational tori
for the exceptional Steinberg endomorphism
\cite{Carter,MTgroups}. Thus \(G\) is simple of index two and
\[
             |G|=13d,\qquad d=2^{11}\cdot 3^3\cdot5^2
                                  =2048\cdot675 .
\]

\begin{lemma}\label{Ti:lem:two}
A subgroup \(P\) of order thirteen has centralizer \(P\)
in \(\widetilde G\). Its normalizer acts with order twelve
in \(\widetilde G\) and six in \(G\). The restriction
of the Steinberg character of \(\widetilde G\) is a sum of
two distinct irreducibles of degree \(2048\) in \(G\).
Each of these distinguishes the two classes on
\(P\setminus\{1\}\).
\end{lemma}
\begin{proof}
Put a generator \(t\) in a rational torus \(\mathbf T\)
of the algebraic group. On the cocharacter lattice the
square of the Steinberg endomorphism is \(2c\) with
\(c\) in the Weyl group \(W\). Since \(2\) has order
twelve modulo thirteen and \(13\nmid |W|\), the
characteristic polynomial of \(c\) in rank four is
\(\Phi_{12}\). Indeed on the thirteen-torsion of
\(\mathbf T\), \(t\) gives an eigenvector with eigenvalue
\(2^{-1}\). The cyclotomic factor giving this eigenvalue
must have index twelve, already of degree four.

By \cref{lem:regular} with \(A=c\) the full centralizer
is the torus. Even the torus fixed
by the square of the endomorphism has order
\(\Phi_{12}(2)=13\), so the asserted centralizer follows.
The Weyl element \(c\) commutes with the endomorphism
on the lattice. By Lang's theorem on \(\mathbf T\) it
lifts to a rational normalizer element, inducing the
power \(2^{-1}\) on \(P\). Since \(P\) lies in \(G\),
the Frattini argument shows that the normalizer in \(G\)
has index two in that in \(\widetilde G\). Conjugacy
between generators is exactly conjugacy in their normalizer.

Steinberg has degree \(4096\), which cannot be an
irreducible degree in \(G\), since it does not divide
\(|G|\). Clifford theory at index two gives two
constituents as stated, interchanged by every element
outside \(G\). Their values on \(t\) sum to \(1\) or
\(-1\) by the Steinberg formula at a regular semisimple
element \cite[Chapter 7]{Carter}. Equality of the two
values would violate algebraic integrality. An element
of the normalizer outside \(G\) interchanges the two
classes on \(P\setminus\{1\}\), proving the last assertion.
\end{proof}

\section{The signed degrees}
By \cref{Ti:lem:two} the group has an irreducible of
prime-power degree. As in \cref{sec:local} assume the
center simple. Apply \eqref{eq:shape} at thirteen with
\(T=P\) and \(r=6\). We use the general column statements
before \eqref{eq:DL} since we are working in the derived
subgroup. Write \(Y_1,Y_2\) for the two varying positions,
of common degree \(d_*\). Thus
\[
 F(V_j)=\Ind_P^G(1-\xi_j),\qquad
 V_j=\sum_{i\in I}c_i e_i+
       \sigma(e_{Y_j}+b(e_{Y_1}+e_{Y_2})),\qquad c_0=1.
\]
Interchanging the varying positions and changing the sign
of \(\sigma\) replaces \(b\) by \(-1-b\), so take
\(b\ge0\). We have \(\sum c_i^2=6-2b(b+1)\).

\begin{lemma}\label{Ti:lem:degree}
One has
\[
 d_*\ge2048,\qquad d_*\mid d,\qquad
                 d_i\mid c_i d,\quad d_i\equiv c_i\bmod13
                                  \quad(i\in I).
\]
\end{lemma}
\begin{proof}
The restriction of either constituent in \cref{Ti:lem:two} to
\(P\) has constant linear multiplicities within each of the
two orbits. If the two multiplicities were equal,
its values would be constant off the identity.
By reciprocity, therefore, its coefficient in
\(F(V_1-V_2)=\sigma(\chi_{Y_1}-\chi_{Y_2})\) is nonzero.
The lower bound follows by positivity after forgetting.

Use \eqref{eq:ci} at the constant positions.
For a generator \(t\) the canonical label \(X_t\) has
degree \(d\). For the varying positions the difference of their values
at \(t\) is up to sign the difference of the two orbit
sums, also directly from \(F(V_1-V_2)\).
The square of this difference is thirteen.
Indeed the orbits are the squares and nonsquares,
and the quadratic Gauss sum is real, of squared
absolute value thirteen. Thus \(d_*\) divides \(d\)
away from thirteen by symmetry. In detail, the difference
of the two eigenvalues at \(X_t\) is \(d/d_*\) times
that Gauss sum up to sign, and lies in \(\OO\).
At thirteen
all positions have degree prime to thirteen by
\cite[Theorem 2.1]{U}.
\end{proof}

\begin{lemma}\label{Ti:lem:gap}
Every nonunit degree exceeds ninety. One has \(b=0\)
and all \(c_i\) are signs.
\end{lemma}
\begin{proof}
Both charges have prime order, so \eqref{eq:gap}
holds with \(a_{13}=13/2\). Since \(|I|\le6\) and
\((13/2)(90/13)^6<d\), we have the first assertion.
If \(b>0\) then \(|I|\le2\), and
if any \(|c_i|\ge2\) then \(|I|\le3\).
In either case
\((13/2)(675/13)^3<d\), so all nonunit degrees
would exceed \(675\). By \cref{Ti:lem:degree} every
nonunit constant degree would then be even, since
the odd part of \(d\) is \(675\) and \(|c_i|\le2\).
The varying degree too is even since it exceeds \(675\)
and divides \(d\). This contradicts the signed degree
equation with unit contribution one.
\end{proof}

\section{The contradiction modulo thirty-two}

Since \(d_*\equiv\pm6\bmod13\), the bound
\(d_*\ge2048\) and \(d_*\mid2^{11}\cdot675\) imply
\(32\mid d_*\). In fact for \(v_2(d_*)\le4\) the odd
part must be at least \(128\), hence \(135,225\)
or \(675\). Only \(675\) is large enough at valuations
two or three, and its products by \(4,8\) have residues
\(-4,-8\). At valuation four the three possibilities
have residues \(2,-1,-3\). None qualifies.

At each of the five nonunit constant positions write
\[
              d_i=2^a3^u5^v,\qquad
                  0\le u\le3,\quad0\le v\le2.
\]
The condition \(d_i\equiv\pm1\bmod13\) gives
\(a+4u+3v\equiv0\bmod6\), since two has order twelve
and \(3,5\) are its fourth and ninth powers.
For \(a<5\), parity fixes \(v=1\) at odd \(a\)
and \(v\in\{0,2\}\) at even \(a\). Reduction modulo
three fixes \(u\equiv-a\bmod3\).
Dropping degrees at most ninety gives the following
short list of signed contributions.
\[
\begin{array}{c|ccccc}
 a&0&1&2&3&4\\ \hline
 c_i d_i &-675&\text{none}&300&1080&144,\ -3600 .
\end{array}
\]
The signs are determined by \(c_i\equiv d_i\bmod13\).

Let \(j\) count the odd contributions. The signed
degree equation gives \(1-675j\equiv0\bmod4\), so
\(j=3\). The two remaining contributions must sum to
\(2024\equiv8\bmod32\). Modulo eight the term \(300\)
would have to occur twice, but \(600\not\equiv8\bmod32\).
Thus exactly one term is \(1080\) by reduction modulo
sixteen. The other has residue sixteen modulo thirty-two
and is \(144\) or \(-3600\).
The absolute value of the sum over all constants is now
\(800\) or \(4544\). The former is below \(2048\) and
the latter has a prime factor \(71\). Both contradict
\cref{Ti:lem:degree}, since that absolute value is \(d_*\).
This proves \cref{Ti:goal}.

\section{Proof of the main theorem}
\begin{proof}
For the Suzuki groups and the small Ree groups apply
\cref{thm:rankone}, and for triality apply \cref{Tr:goal}.
The split groups of type \(G_2\) are covered by
\cref{G:goal}. The large Ree groups and the Tits group
are covered by \cref{Re:goal,Ti:goal}. The other two
derived groups follow by the isomorphisms in
\cref{sec:introduction}.
\end{proof}
\phantomsection
\addcontentsline{toc}{section}{Acknowledgments}
\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work
(Grant~12471031).
\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\normalsize
\raggedright

\endgroup
\par\medskip
{\small\noindent\textsc{Beijing Institute of Mathematical Sciences and
Applications, Huairou District, Beijing 101408, China}\par
\noindent\emph{Email address:}
\href{mailto:sebastienpalcoux@gmail.com}{\nolinkurl{sebastienpalcoux@gmail.com}}\par}

\begin{thebibliography}{99}
\setlength{\itemsep}{7.5pt plus 1pt minus 1pt}
\setlength{\parsep}{0pt}
\bibitem{Carter}
R. W. Carter, \emph{Finite Groups of Lie Type. Conjugacy Classes
and Complex Characters}, Wiley, Chichester, 1985.

\bibitem{Craven}
D. A. Craven, \emph{Perverse equivalences and Brou\'e's conjecture II. The cyclic case}, \arxiv{1207.0116v1}.

\bibitem{DM}
F. Digne and J. Michel,
\emph{Representations of Finite Groups of Lie Type},
London Mathematical Society Student Texts \textbf{21},
Cambridge University Press, Cambridge, 1991.
\doi{10.1017/CBO9781139172417}.

\bibitem{KLST}
W. Kimmerle, R. Lyons, R. Sandling and D. N. Teague,
\emph{Composition factors from the group ring and Artin's
theorem on orders of simple groups}, Proc. London Math.
Soc. (3) \textbf{60} (1990), no.~1, 89--122.
\doi{10.1112/plms/s3-60.1.89}.

\bibitem{MTgroups}
G. Malle and D. Testerman,
\emph{Linear Algebraic Groups and Finite Groups of Lie Type},
Cambridge Studies in Advanced Mathematics 133,
Cambridge University Press, 2011.

\bibitem{PalcouxHexagon}
S. Palcoux, \emph{Categorifications of the character rings of
non-abelian finite simple groups}, \hexagon{2612.04396v1},
19 December 2026.

\bibitem{A}
S. Palcoux, \emph{Tensor recognition for finite simple groups of type \(A\)},
\hexagon{2701.01515v1} (2027).

\bibitem{U}
S. Palcoux, \emph{Tensor recognition for finite simple groups of type \({}^2A\)},
\hexagon{2701.02047v1} (2027).
\end{thebibliography}
\end{document}